\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,pdftitle={Ideal generation for general reduced projective points},pdfauthor={Vlado Vojdanovski}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\DeclareMathOperator{\rank}{rank}

\title[Ideal generation for general points]{Ideal generation for general reduced projective points}
\author{Vlado Vojdanovski}
\date{}
\begin{document}
\begin{abstract}
We prove the Ideal Generation Conjecture for general reduced points
in projective space over an algebraically closed field of
characteristic zero. Equivalently, if the ideal of the points has
initial degree $D$, multiplication by linear forms from degree $D$
to degree $D+1$ has maximal rank. The proof combines hyperplane
specialization with a construction using two transverse hyperplanes.
In the latter construction, motion of their common trace gives
the required rank. A uniform induction for all degrees $D\ge4$
reduces the theorem to explicit quadratic and cubic constructions.
\end{abstract}
\maketitle

\section{Introduction}

Let $Z$ be a general set of $p$ points in $\mathbb P^{n-1}$, and let
$I_Z\subset S=k[x_1,\ldots,x_n]$ be its homogeneous ideal.
The Hilbert function of $S/I_Z$ is
$\min\{p,\dim_k S_j\}$ in degree $j$.
Determining the minimal generators of $I_Z$ asks a further question:
how much of its first nonzero component is needed to generate the
next one? The Ideal Generation Conjecture predicts that
multiplication by linear forms has the largest rank allowed by
these dimensions.

The minimal generators of ideals of general points were studied by
Geramita and Orecchia \cite{GO82} and Geramita and Maroscia \cite{GM84}.
For a recent formulation of the conjecture and its relation to
ideals generated by a single homogeneous component, see
Gesmundo, Kayser, and Telen \cite[Sections~2.2--2.3]{GKT25}.
We prove the following statement.

\begin{theorem}\label{thm:igc}
Let $k$ be an algebraically closed field of characteristic zero,
let $n\ge2$ and $D\ge2$, and put
\[
 N_j(n)=\binom{n+j-1}{j}.
\]
For every integer $p$ satisfying
\[
 N_{D-1}(n)\le p<N_D(n),
\]
a general reduced set $Z$ of $p$ points in $\mathbb P^{n-1}$ has
maximal-rank multiplication
\[
 (I_Z)_D\otimes_k S_1\longrightarrow (I_Z)_{D+1}.
\]
\end{theorem}

In particular, put $r=N_D(n)-p$. The ideal has $r$ minimal
generators in degree $D$ and
\[
 \max\left\{0,(n-1)\left(\frac{N_D(n)}{D+1}-r\right)\right\}
\]
in degree $D+1$. There are no generators in higher degrees:
the scalar postulation of general points gives
$(D+1)$-regularity of their ideal sheaf.
For a set of points spanning a proper linear subspace, its linear
equations can first be split off and the theorem applied in its span.

The proof treats ideal generation as interpolation for
$\Omega_{\mathbb P^{n-1}}(D+1)$ via the Euler sequence.
This places the argument within the vectorial Horace method;
compare Hirschowitz and Simpson \cite{HS96} and
Lauze \cite[Section~3]{Lauze95}.
All the specialization arguments used here are developed explicitly.

For every $D\ge4$, we deduce the degree-$D$ statement from the
statements in degrees $D-1$ and $D-2$. At fixed degree, hyperplane
specialization, including a two-level step for fractional critical
counts, covers $n\le D(D-1)+1$.
For larger $n$, we use two hyperplanes with common trace
$\mathbb P^{n-3}$. Scalar interpolation identifies both the kernel
and the cokernel of a specialized evaluation map. Moving the trace
in its two normal directions then supplies a maximal-rank first
variation. When the trace itself has a kernel, one residual point
with a free projection detects it.

The quadratic and cubic cases start this induction. Their explicit
constructions and finite determinant calculations are given in
Appendices~\ref{sec:quadratic}--\ref{sec:cubic-determinants}.
Degree four is the first application of the same induction:
the hyperplane steps reach thirteen variables, and the two-normal
steps cover every larger dimension.
Section~\ref{sec:induction} assembles the transfers into the proof.

\tableofcontents
\section{Ideal generation and cotangent interpolation}\label{sec:preliminaries}

Throughout, $k$ is an algebraically closed field of characteristic zero.
We write
\[
 S=k[x_1,\ldots,x_n],\qquad
 N_j(n)=\dim_k S_j=\binom{n+j-1}{j},\qquad
 E(n,D)=\frac{N_D(n)}{D+1}.
\]
If $Z$ is a finite reduced set of points, $I_Z$ denotes its
homogeneous ideal and $\mathcal I_Z$ its ideal sheaf.
A statement about general ordered points means that it holds on a
nonempty Zariski open subset of the space of distinct ordered points.
All the conditions considered below are unchanged by reordering.

\subsection{Scalar interpolation and the two critical counts}

General points impose independent conditions on forms: for every $j$,
\begin{equation}\label{eq:scalar-postulation}
 \dim_k(I_Z)_j=\max\{0,N_j(n)-|Z|\}.
\end{equation}
Indeed, evaluation functionals at points span $S_j^*$, since a form
vanishing at every point is zero. Successively choosing independent
functionals gives a configuration of the required rank, and the
nonvanishing of the corresponding minor gives the assertion for
general points. Finitely many such rank conditions hold simultaneously.

Suppose
\begin{equation}\label{eq:initial-cell}
 N_{D-1}(n)\le p<N_D(n),\qquad r=N_D(n)-p .
\end{equation}
For points with the scalar postulation in degrees $D-1,D,D+1$, the
multiplication map
\begin{equation}\label{eq:multiplication}
 \mu_Z:(I_Z)_D\otimes_k S_1\longrightarrow (I_Z)_{D+1}
\end{equation}
has source dimension $nr$ and target dimension $N_{D+1}(n)-p$.
Their difference is
\begin{equation}\label{eq:euler-index}
 nr-\bigl(N_{D+1}(n)-p\bigr)
   =(n-1)\bigl(r-E(n,D)\bigr).
\end{equation}
Thus the critical ideal dimensions are $\lfloor E(n,D)\rfloor$
and $\lceil E(n,D)\rceil$.
They belong to the range in \eqref{eq:initial-cell}: the upper bound
follows from
\[
 E(n,D)\le N_D(n)-N_{D-1}(n)=N_D(n-1),
\]
which is equivalent to $D(n-2)\ge0$.

\begin{lemma}[Reduction to the critical counts]\label{lem:critical-counts}
To prove maximal rank of \eqref{eq:multiplication} for general points
throughout \eqref{eq:initial-cell}, it is enough to prove injectivity
when $r=\lfloor E(n,D)\rfloor$ and surjectivity when
$r=\lceil E(n,D)\rceil$.
\end{lemma}

\begin{proof}
Adding points replaces $(I_Z)_D$ by a subspace, so an injective
multiplication map remains injective.
For surjectivity, let $Y\subset Z$ and assume that evaluation of
degree-$D$ forms on $Z$ is onto. Choose a linear form $\ell$ nonzero
at every point of $Z$ and use the affine trivializations $\ell=1$.
Given $g\in(I_Y)_{D+1}$, scalar interpolation supplies $f\in S_D$
which is zero on $Y$ and agrees with $g$ on $Z\setminus Y$.
Then $f\in(I_Y)_D$ and $g-\ell f\in(I_Z)_{D+1}$.
If $\mu_Z$ is onto, this difference is a sum of linear multiples
of elements of $(I_Z)_D\subset(I_Y)_D$, proving that $\mu_Y$ is onto.
The relevant evaluation kernels form vector bundles on the scalar
postulation open sets; maximal rank of multiplication is an open
condition there. Hence each configuration constructed in this way
proves the assertion for general points of its cardinality.
\end{proof}

We write $\operatorname{IGC}(n,D)$ for the assertion of this lemma
for all the point counts in \eqref{eq:initial-cell}.
We write $\operatorname{Inj}(n,D,r)$ for its injective assertion
at ideal dimension $r$.

\subsection{The Euler sequence}

Let
\[
 \mathcal E_{n,D}=\Omega_{\mathbb P^{n-1}}(D+1).
\]
The Euler sequence identifies its sections with polynomial relations:
\begin{equation}\label{eq:euler-sections}
 H^0(\mathcal E_{n,D})
 =\left\{(F_1,\ldots,F_n)\in S_D^n:
               \sum_{i=1}^n x_iF_i=0\right\}.
\end{equation}
Its rank is $n-1$ and its space of sections has dimension
$nN_D(n)-N_{D+1}(n)$.

\begin{lemma}[Euler evaluation]\label{lem:euler-evaluation}
Suppose $Z$ imposes independent conditions in degrees $D$ and $D+1$.
Then
\[
 \operatorname{ev}_Z:H^0(\mathcal E_{n,D})
       \longrightarrow H^0(\mathcal E_{n,D}|_Z)
\]
and $\mu_Z$ have naturally isomorphic kernels and cokernels.
In particular, they have maximal rank simultaneously.
\end{lemma}

\begin{proof}
Compare the Euler sequence on global sections with its restriction
to $Z$. The two rows
\[
\begin{array}{ccccccccc}
0&\longrightarrow&H^0(\mathcal E_{n,D})&
 \longrightarrow&S_D^n&\longrightarrow&S_{D+1}&\longrightarrow&0\\
&&\downarrow&&\downarrow&&\downarrow\\
0&\longrightarrow&H^0(\mathcal E_{n,D}|_Z)&
 \longrightarrow&H^0(\mathcal O_Z(D))^n&
 \longrightarrow&H^0(\mathcal O_Z(D+1))&\longrightarrow&0
\end{array}
\]
are exact. The last arrow of the bottom row is onto because the
homogeneous coordinates do not all vanish at any point.
The last two vertical arrows are onto by scalar postulation.
The snake lemma gives
\[
0\longrightarrow\ker\operatorname{ev}_Z
 \longrightarrow (I_Z)_D^n
 \xrightarrow{\mu_Z}(I_Z)_{D+1}
 \longrightarrow\operatorname{coker}\operatorname{ev}_Z
 \longrightarrow0,
\]
as required.
\end{proof}

\subsection{Rank under deformation}

All configurations used below are actual point configurations, and
all limiting calculations concern their evaluation maps.
We record the elementary matrix principle used in these calculations.

\begin{lemma}[First variation of rank]\label{lem:first-variation}
Let $A(\varepsilon):V\to W$ be a matrix regular at $\varepsilon=0$,
and put $K=\ker A(0)$ and $Q=\operatorname{coker}A(0)$.
The coefficient of $\varepsilon$ induces a map
$J:K\to Q$. If $J$ has maximal rank, then $A(\varepsilon)$ has
maximal rank for general $\varepsilon$.
\end{lemma}

\begin{proof}
Choose complements to $K$ and to $\operatorname{im}A(0)$.
The block from the first complement to $\operatorname{im}A(0)$
is invertible at zero. Eliminating it leaves a block
$\varepsilon J+O(\varepsilon^2)$ from $K$ to $Q$.
A nonzero maximal minor of $J$ is the leading coefficient
of the corresponding minor of this block.
Together with the invertible block it gives a minor of size
$\rank A(0)+\min\{\dim K,\dim Q\}=\min\{\dim V,\dim W\}$.
\end{proof}

When several open rank conditions are imposed on a single
irreducible parameter space, it is enough to exhibit a point for
each condition separately. Their nonempty open loci then intersect.
In each application below, the parameter space and the projection
to any auxiliary point configuration are specified explicitly.

\section{Hyperplane specialization}
\label{sec:hyperplane}

We write $\operatorname{Inj}(n,D,r)$, respectively
$\operatorname{Surj}(n,D,r)$, when multiplication in degrees $D,D+1$
is injective, respectively surjective, for general points whose
degree-$D$ ideal has dimension $r$. In this notation a point-count
cell is
\[
             1\le r\le N_D(n-1).
\]
All point configurations below are ordered and have distinct points.
Conditions are called independent when evaluation onto their stated
condition space is surjective. Their parameter spaces, as well as
the open subsets obtained by
requiring points to avoid a fixed hyperplane, are irreducible.

\begin{lemma}[Ordinary hyperplane specialization]
\label{lem:ordinary-hyperplane}
Let $n\ge3$, $D\ge2$, and suppose the counts below belong to their
point-count cells.
\begin{enumerate}
\item If $\operatorname{Inj}(n-1,D,r_2)$ and
$\operatorname{Inj}(n,D-1,r_1)$ hold, and
\[
                  (n-1)r_1+r_2\le N_D(n-1),
\]
then $\operatorname{Inj}(n,D,r_1+r_2)$ holds. The case $r_1=0$
is allowed, with no residual injectivity assumption.
\item If $\operatorname{Surj}(n-1,D,r_2)$ and
$\operatorname{Inj}(n,D-1,r_1)$ hold, where $r_1\ge1$, and
\[
                  (n-1)r_1+r_2\ge N_D(n-1),
\]
then $\operatorname{Surj}(n,D,r_1+r_2)$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $H=(h=0)$ and $R=S/(h)$. Choose points $Z_1$ off $H$,
independent in degree $D-1$, and points $Z_2$ on $H$, independent
in degree $D$, so that
\[
 W=I_{Z_1}(D-1),\qquad V_H=I_{Z_2,H}(D),\qquad
 \dim W=r_1,\quad \dim V_H=r_2.
\]
Let $\rho:S\to R$ be restriction, $V=I_{Z_1\cup Z_2}(D)$, and
$U=\rho(WS_1)$. A lift of a polynomial on $H$ can be corrected at
$Z_1$ by a multiple of $h$, since degree-$(D-1)$ evaluation on
$Z_1$ is onto. Consequently
\[
 0\longrightarrow hW\longrightarrow V
      \xrightarrow{\rho}V_H\longrightarrow0,\qquad
 I_{Z_1}(D)\xrightarrow{\rho}R_D\longrightarrow0.
\]
The second map has kernel $hW$, and
$WS_1\cap hS_{D-1}=hW$: if $hG$ vanishes on $Z_1$, then
$G$ vanishes there because $h$ is nonzero at those points.
Thus residual injectivity gives $\dim U=(n-1)r_1$.

Choose $Z_1$ first. Evaluation of the fixed space $U$ at general
points of $H$ has maximal rank. Indeed, unless the current kernel
is zero, a further point can be chosen where one of its nonzero
polynomials does not vanish. This constructs a maximal-rank
evaluation, and a nonzero minor makes the condition open.
It follows that, simultaneously with the asserted trace
multiplication property, we may arrange
$U\cap V_H=0$ in the first case and $U+V_H=R_D$ in the second.

Choose a basis $w_j$ of $W$ and lifts $\widetilde g_i$ of a basis
$g_i$ of $V_H$. In the injective case, a relation
\[
          \sum_j hw_j a_j+\sum_i\widetilde g_i b_i=0,
          \qquad a_j,b_i\in S_1,
\]
restricts to a trace relation. Trace injectivity gives
$b_i=c_i h$, with $c_i\in k$. Divide by $h$ and restrict once
more. The resulting combination $\sum_i c_i g_i$ belongs to
$U\cap V_H$, so every $c_i$ vanishes. Residual injectivity now
gives $a_j=0$.

In the surjective case, let $\widetilde G$ denote the span of the
lifts. Since $WS_1+\widetilde G$ maps onto $R_D$ and contains
$hW$, it equals $I_{Z_1}(D)$. For
$F\in I_{Z_1\cup Z_2}(D+1)$, trace surjectivity allows us to
subtract an element of $\widetilde G S_1$ with the same trace.
The remainder is $hG$ with
$G\in I_{Z_1}(D)=WS_1+\widetilde G$, and therefore belongs to
$VS_1$. Finally, the exact sequence for $V$ gives the required
scalar postulation; openness passes the conclusion to general
points.
\end{proof}

\begin{corollary}[Integral trace]
\label{prop:integral-transfer}
Suppose $E(n-1,D)$ is an integer, the ideal generation statement
holds in degree $D$ in $n-1$ variables, and
\[
 \operatorname{Inj}\left(n,D-1,
           \left\lceil\frac{N_{D-1}(n)}{D+1}\right\rceil\right)
\]
holds. Then both critical degree-$D$ counts in $n$ variables
have maximal rank.
\end{corollary}

\begin{proof}
Set $r_2=E(n-1,D)$ and $x=N_{D-1}(n)/(D+1)$. The identities
\[
 E(n,D)=E(n-1,D)+x,\qquad
 (n-1)x+E(n-1,D)=N_D(n-1)
\]
show that the two cases of Lemma~\ref{lem:ordinary-hyperplane},
with $r_1=\lfloor x\rfloor$ and $r_1=\lceil x\rceil$, give
the injective and surjective critical counts.
\end{proof}

\begin{lemma}[The projective plane]
\label{lem:plane-base}
For every $D\ge2$, the ideal generation statement holds for
general points of $\mathbf P^2$.
\end{lemma}
\begin{proof}
On $\mathbf P^1$, the ideal of $D$ distinct points is generated
by their product of linear equations. Its multiplication map
from degree $D$ to degree $D+1$ is an isomorphism.
For $\mathbf P^2$ we prove the critical assertions with
\[
 r_{\rm inj}=\left\lfloor\frac{D+2}{2}\right\rfloor,\qquad
 r_{\rm surj}=\left\lceil\frac{D+2}{2}\right\rceil.
\]
In degree one, one linear form gives injectivity, and the two
linear equations of a point give surjectivity. For $D\ge2$,
apply Lemma~\ref{lem:ordinary-hyperplane} with $r_2=1$.
On the injective side take $r_1=\lfloor D/2\rfloor$, and on
the surjective side take $r_1=\lceil D/2\rceil$. Both residual
counts are on the preceding degree's injective side, and
\[
 2\lfloor D/2\rfloor+1\le D+1
       \le2\lceil D/2\rceil+1.
\]
These are precisely the two required inequalities.
\end{proof}

\subsection{A differential hyperplane step}
\label{sec:differential}

Write $H=(x_n=0)$, $R=k[x_1,\ldots,x_{n-1}]$, and
\[
 \Sigma_t=\left\{(f_1,\ldots,f_n)\in S_t^n:
                    \sum_i x_i f_i=0\right\},\qquad
 \mathcal E_{t-1}=S_{t-1}^{\,n-1}.
\]
Use $\Sigma'_t$ for the corresponding space over $R$. Thus
$\Sigma_t=H^0(\mathbf P^{n-1},\Omega_{\mathbf P^{n-1}}(t+1))$.
For $g=(g_i)\in\mathcal E_{t-1}$ put
$u_g=\sum_{i<n}x_i g_i$. There are two exact sequences
\begin{align}
 0\longrightarrow\mathcal E_{t-1}
 &\longrightarrow\Sigma_t\longrightarrow\Sigma'_t
 \longrightarrow0,
 &g&\longmapsto(x_ng_1,\ldots,x_ng_{n-1},-u_g),
 \label{eq:first-sequence}\\
 0\longrightarrow\Sigma_{t-1}
 &\longrightarrow\mathcal E_{t-1}
 \longrightarrow R_t\longrightarrow0,
 &&g\longmapsto\overline{u_g}.
 \label{eq:second-sequence}
\end{align}
In the first sequence the last map restricts the first $n-1$
components to $H$; a trace relation extends simply by using the
same polynomials in $S$ and adding a zero last component.
In the second sequence, $\overline{u_g}=0$ means
$u_g=x_n\phi$, so $(g,-\phi)\in\Sigma_{t-1}$; surjectivity is
the equality $R_1R_{t-1}=R_t$.

At $y\in H$ write
$T_y=\{v\in k^{n-1}:\sum_{i<n}y_iv_i=0\}$.
A \emph{trace condition} at $y$ asks that the first $n-1$
components of a section vanish there. It has $n-2$ scalar
components. More generally a \emph{partial trace condition}
specified by $L\subset T_y$ asks that those components lie in
$L$. These conditions will only be used as intermediate linear
conditions; the final configurations consist of ordinary points.

\begin{lemma}[Moving one point off the hyperplane]
\label{lem:moving-point}
Impose on $\Sigma_t$ full point conditions at $Z_{\rm off}$
off $H$ and $Z_{\rm on}$ on $H$, together with trace conditions
at $T\subset H$ and, if desired, a partial trace condition at a
further point. Let $B\subset\Sigma'_t$ be the space satisfying
the resulting trace conditions. Choose a further $y_0\in H$
such that evaluation $B\to T_{y_0}$ is injective, and put
$L=\operatorname{ev}_{y_0}(B)$. On $\mathcal E_{t-1}$ consider
the residual conditions
\[
 g(Z_{\rm off})=0,\qquad
 u_g(Z_{\rm on})=0,\qquad g(y_0)\in L.                 \tag{*}
\]
If these conditions have zero kernel, then adjoining a general
point on the chosen line with a general nonzero parameter gives zero kernel on
$\Sigma_t$. If the trace conditions and the residual conditions
\textup{(*)} are both independent, then all the resulting
conditions on $\Sigma_t$ are independent.
\end{lemma}

\begin{proof}
Take a vector $v$ with $v_n\ne0$ and move the point along
$y_s=[y_0+sv]$. In the injective case, a nonzero generic kernel
would yield, after clearing denominators and dividing by a
power of $s$, a polynomial relation
$f(s)=f_0+sf_1+\cdots$ with $f_0\ne0$ and $f(s)(y_s)=0$.
The trace of $f_0$ belongs to $B$ and vanishes at $y_0$, so it
is zero. Sequence~\eqref{eq:first-sequence} gives
$f_0=(x_ng,-u_g)$, with $g$ satisfying the first two residual
conditions. The coefficient of $s$ in the first $n-1$
components at $y_s$ gives
\[
                 v_n g(y_0)+\overline{f'_1}(y_0)=0.
\]
Since the trace of $f_1$ belongs to $B$, this says $g(y_0)\in L$.
The residual hypothesis gives $g=0$, contrary to $f_0\ne0$.

For independence, let $A$ be the space satisfying the fixed
conditions, before adjoining $y_s$, and let $M(s)$ be evaluation
at $y_s$ on $A$. The exact evaluation diagram for
\eqref{eq:first-sequence} shows that the fixed conditions are
independent and $A\to B$ is onto. Put $b=\dim B=\dim L$.
Residual independence implies that
\[
 K=\{g:g(Z_{\rm off})=0,\ u_g(Z_{\rm on})=0\}
       \longrightarrow k^{n-1}/L
\]
is onto. Therefore $M(0)$ has image of dimension $b+1$:
the $b$ trace components in $L$, and the last component
$-u_g(y_0)$. Its kernel consists of $(x_ng,-u_g)$ with
$g\in K$ and $u_g(y_0)=0$. The first derivative, modulo
$\operatorname{im}M(0)$, is
$g\mapsto v_ng(y_0)\bmod L$, and maps onto $T_{y_0}/L$.
It has rank $n-2-b$.

For a matrix $M(s)=M_0+sM_1+\cdots$, the rank for general
$s$ is at least
$\operatorname{rank}M_0+
\operatorname{rank}(\ker M_0\to\operatorname{coker}M_0)$,
where the second map is induced by $M_1$. To see this, put
$M_0$ in block form with an identity block; the relevant larger
minor has a nonzero leading coefficient. Here the lower bound
is $(b+1)+(n-2-b)=n-1$, the full fiber dimension.
\end{proof}

\begin{lemma}[Removing the scalar trace]
\label{lem:scalar-trace}
In a problem on $\mathcal E_{t-1}$, allow full vector
conditions, scalar conditions $u_g(y)=0$ on $H$, and partial
conditions $g(y)\in L\subset T_y$ on $H$. Let $Y$ be the set of
points of $H$ occurring in any of these conditions. If
$|Y|=N_t(n-1)$ and evaluation $R_t\to k^Y$ is an isomorphism,
then the problem has the same kernel and cokernel as the
following problem on $\Sigma_{t-1}$: keep full conditions off
$H$, turn full vector conditions on $H$ into trace conditions,
retain partial trace conditions, and discard scalar conditions.
\end{lemma}
\begin{proof}
Every condition at $y\in Y$ implies $\overline{u_g}(y)=0$.
In the evaluation diagram for \eqref{eq:second-sequence}, the
quotient condition space is thus exactly $k^Y$. Its evaluation
map from $R_t$ is an isomorphism. On the kernel, the conditions
are precisely those listed: off $H$, the first $n-1$ components
determine the last component of a syzygy, whereas on $H$ they
give its trace. The kernel-cokernel exact sequence of this
diagram proves the assertion.
\end{proof}

\begin{lemma}[A fixed partial trace condition]
\label{lem:fixed-partial}
Suppose ideal generation holds in degree $t$ in $n-1$
variables. Fix $y\in H$ and $L\subset T_y$, with $\dim L=c$.
For $k$ general points $P\subset H$, chosen after $(y,L)$,
the space
\[
       \{\beta\in\Sigma'_t:\beta(P)=0,\ \beta(y)\in L\}
\]
has dimension
$\max\{0,\dim\Sigma'_t-(n-2)k-(n-2-c)\}$.
The same assertion holds after one further general point is
added, provided $k,k+1,k+2$ all lie in the degree-$t$ point-count
cell.
\end{lemma}
\begin{proof}
The ideal generation statements at $k$ and $k+1$ determine
the rank of evaluation at $y$ on $\Sigma'_t(P)$. Its image
has dimension $\min\{\dim\Sigma'_t(P),n-2\}$. For a general
$c$-plane $L$ in $T_y$, intersection with that image therefore
has the expected dimension. The asserted dimension is the
smallest possible one, so it defines a nonempty open condition.
The stabilizer of $y$ in $\operatorname{PGL}(H)$ acts on
$T_y$ through the full general linear group, up to scalar, and
acts transitively on its $c$-planes. Consequently the good open
has a nonempty fiber over every fixed $L$. Repeat the same
argument with $k+1$ points, using the assertion at $k+2$.
\end{proof}

\begin{lemma}[Selection of scalar conditions]
\label{lem:scalar-selection}
Let $t\ge2$, let $Z$ be general points off $H$ with
$|Z|\ge N_{t-2}(n)$, and put $W=I_Z(t-1)$, $\dim W=\rho\ge1$.
Suppose multiplication $W\otimes S_1\to S_t$ is injective.
Choose general points $P\subset H$ after $Z$, with
$|P|\ge(n-1)\rho$. Let $y_0\in H$ satisfy $W(y_0)\ne0$,
and let $L\subset T_{y_0}$ be any $c$-dimensional subspace;
$L$ may depend on $P$. Set
\[
 K^\infty=\{g\in W^{n-1}:g(y_0)\in L\},\qquad
 k_0=(n-1)\rho-(n-1-c).
\]
Then $\dim K^\infty=k_0$, and scalar evaluation
$g\mapsto(u_g(z))_{z\in P}$ is injective on $K^\infty$.
For $0\le q\le|P|$, one may select $q$ points of $P$ whose scalar conditions
kill $K^\infty$ if $q\ge k_0$, or are independent on it if
$q\le k_0$.
\end{lemma}
\begin{proof}
Restriction $W\to\overline W$ is injective because its kernel is
$x_nI_Z(t-2)=0$. Moreover,
$\overline W\otimes R_1\to R_t$ is injective. Indeed, a trace
relation lifts to
$\sum_jw_j\ell_j=x_nG$ with $G\in W$. Expanding $G$ in a
basis $w_j$ gives a linear relation on $W$; its injectivity
forces every $\ell_j$ to be zero. Hence
$U=\overline W R_1$ has dimension $(n-1)\rho$, and evaluation
on general $P$ is injective on all of $U$.
It is therefore injective on the scalar polynomials $u_g$
arising from $K^\infty$. Since some member of $W$ is nonzero
at $y_0$, evaluation $W^{n-1}\to k^{n-1}$ is onto, which
gives the stated dimension. Selecting independent rows of
this injective evaluation proves both conclusions.
\end{proof}

\subsection{The two-level transfer}
\label{sec:two-level}

\begin{proposition}[Fractional trace]
\label{prop:fractional-trace}
Let $n\ge4$, $D\ge3$. Suppose ideal generation holds at
$(n-1,D)$ and $(n-1,D-1)$, and $E(n-1,D)$ is not integral.
Define
\begin{align*}
 q_0&=N_D(n-1)-\lceil E(n-1,D)\rceil,&
 b_0&=(n-2)(\lceil E(n-1,D)\rceil-E(n-1,D)),\\
 \tau&=\lfloor E(n-1,D)\rfloor,&
 D_1&=(n-1)N_{D-1}(n-1)-N_{D+1}(n-1),\\
 q_1&=\lfloor D_1/(n-2)\rfloor,& b_1&=D_1-(n-2)q_1.
\end{align*}
Let $a$ and $a'$ be the least nonnegative residues of
$N_{D+1}(n-1)$ and $-N_{D+1}(n-1)$ modulo $n-1$, and put
\[
 \rho_I=\frac{q_1+n-1-a-b_1}{n-1},\qquad
 \rho_S=\frac{q_1+n-1+a'-b_1}{n-1}.
\]
Assume
\[
 D_1\ge0,\quad
 1\le\rho_I\le\rho_S\le N_{D-2}(n-1),\quad
 \tau+q_1\ge(n-1)\rho_S,\quad
 \operatorname{Inj}(n,D-2,\rho_S).
\]
Assume also that $k,k+1,k+2$, where $k=\tau+q_1$, belong to
the degree-$(D-1)$ point-count cell on $H$; equivalently,
\[
       N_{D-2}(n-1)\le k,\qquad k+2<N_{D-1}(n-1).
\]
Then both critical degree-$D$ counts in $n$ variables have
maximal rank.
\end{proposition}

\begin{proof}
Let $r=\lfloor E(n,D)\rfloor$ or $\lceil E(n,D)\rceil$ and
$p=N_D(n)-r$. First fix $q_0$ general points $A\subset H$
and one further general $y^*\in H$. The degree-$D$ trace
space
$B_D=\{\beta\in\Sigma'_D:\beta(A)=0\}$
has dimension $b_0$, and evaluation at $y^*$ is injective.
These are exactly the surjective and injective critical
assertions at $(n-1,D)$. Set $L^*=\operatorname{ev}_{y^*}(B_D)$.
Lemma~\ref{lem:moving-point} reduces the problem to the
residual vector conditions
\[
         g(Z_1)=0,\qquad u_g(A)=0,\qquad g(y^*)\in L^*,
         \qquad |Z_1|=p-q_0-1,
\]
on $\mathcal E_{D-1}$.

Specialize $\tau$ of the points of $Z_1$ to a set
$T\subset H$, leaving a set $Z$ of
$p-N_D(n-1)$ full points. Since
$q_0+1+\tau=N_D(n-1)$, the scalar evaluation on
$A\cup\{y^*\}\cup T$ can be made an isomorphism.
Lemma~\ref{lem:scalar-trace} then reduces the residual problem
to $\Sigma_{D-1}$ with full points $Z$, trace conditions at
$T$, and the fixed partial trace condition $(y^*,L^*)$.

We now construct this latter problem. Choose general points
$Z_{\rm off}$ off $H$ with
\[
 |Z_{\rm off}|=p-N_D(n-1)-q_1-1,
\]
then general $P\subset H$ with $|P|=\tau+q_1$, and finally
a general $y_0\in H$. Put $W=I_{Z_{\rm off}}(D-2)$. Direct
substitution gives
\[
 \dim W=r+q_1+1-N_{D-1}(n-1)
       =\begin{cases}\rho_I,&r=\lfloor E(n,D)\rfloor,\\
                       \rho_S,&r=\lceil E(n,D)\rceil.
         \end{cases}
\]
In particular these numbers are integers. The assumed cell
bound gives $|Z_{\rm off}|\ge N_{D-3}(n)$, and the required
injectivity of $W$ follows from the hypothesis and point
addition.

Write $\sigma'_t=\dim\Sigma'_t$. The identity
\[
 \sigma'_{D-1}-(n-2)\tau-(n-2-b_0)=D_1
\]
and Lemma~\ref{lem:fixed-partial} show that
\[
 B=\{\beta\in\Sigma'_{D-1}:
                    \beta(P)=0,\ \beta(y^*)\in L^*\}
\]
has dimension $b_1$, and evaluation at $y_0$ is injective.
Let $L=\operatorname{ev}_{y_0}(B)$. The crucial point is that
$B$ and $L$ depend on the whole set $P$, before it is
partitioned. Lemma~\ref{lem:scalar-selection}, applied with
$t=D-1$, is valid for this $L$ even though it depends on $P$.
Its remaining dimension is
\[
 k_0=(n-1)\dim W-(n-1-b_1)
       =\begin{cases}q_1-a,&\text{injective side},\\
                       q_1+a',&\text{surjective side}.
         \end{cases}
\]
Thus $q_1$ scalar conditions selected from $P$ kill the
residual kernel in the first case, and are independent in
the second case. Call the selected set $Z_{\rm on}$ and put
$T=P\setminus Z_{\rm on}$. Lemma~\ref{lem:moving-point}
at degree $D-1$ gives the required rank after adjoining a
point moving off $y_0$. This supplies $Z$ with exactly the
prescribed number of full points.

It remains to ensure that the two specializations use the
same choices. Keep $(A,y^*,L^*)$ fixed. The construction
just given proves that the required rank is a nonempty open
condition on the actual parameter space
\[
                   H^\tau\times(\mathbf P^{n-1})^{|Z|}.
\]
That space is irreducible. The condition that $Z$ avoid $H$
is dense open. Independently, the condition that
$A\cup\{y^*\}\cup T$ interpolate $R_D$ is nonempty open:
the fixed points $A\cup\{y^*\}$ already impose independent
conditions and can be completed by general points.
Intersect these opens. Lemma~\ref{lem:scalar-trace} now
applies to this same configuration, after which openness
allows the points $T$ in the vector problem to move off
$H$. Finally apply Lemma~\ref{lem:moving-point} in degree
$D$ at $y^*$.

Scalar degree-$D$ postulation can also be imposed in this
intersection. The points off $H$ are general and no more
numerous than $N_{D-1}(n)$; the trace points
$A\cup\{y^*\}$ impose independent degree-$D$ conditions.
Lifting a trace polynomial and correcting the off-hyperplane
values by $x_n$ times a degree-$(D-1)$ polynomial proves
onto scalar evaluation at the specialized configuration.
It remains onto after the final movement. The Euler
evaluation criterion (Lemma~\ref{lem:euler-evaluation}) identifies the resulting
maximal ranks with the required multiplication ranks.
\end{proof}

\section{Two normal directions and an integral trace}
\label{sec:integral-two-normal}

The preceding hyperplane construction has a numerical limit.  Beyond
that limit we use a subspace of codimension two and move its points in
the two independent normal directions.  We first prove the transfer
when the evaluation map on the trace is square.  The same construction,
with one additional free projection, will treat the nonsquare case.

\subsection{Three interpolation facts}

We record the linear algebra used in both constructions.  A finite
dimensional space of scalar polynomials has maximal-rank evaluation at
general points of an irreducible affine open set: choose the points
successively, observing that a nonzero polynomial cannot vanish on that
open set.  The statement also holds for homogeneous polynomials after
choosing an affine chart.

\begin{lemma}[Two groups of scalar evaluations]
\label{lem:two-group-evaluation}
Let \(V\) be a finite dimensional subspace of \(V_A\oplus V_B\), where
\(V_A,V_B\) are spaces of scalar polynomials on irreducible varieties.
Write
\[
 a=\dim V,\qquad
 h_A=\dim\bigl(V\cap(V_A\oplus0)\bigr),\qquad
 h_B=\dim\bigl(V\cap(0\oplus V_B)\bigr).
\]
If \(h_A,h_B\le b\), evaluation of the first component at \(b\)
general points and of the second component at \(b\) independently
general points has kernel of dimension \(\max(0,a-2b)\).
Both evaluations can simultaneously be chosen injective on their
respective pure subspaces.
\end{lemma}

\begin{proof}
The first projection has dimension \(a-h_B\).  Its evaluation at \(b\)
general points has maximal rank; hence the kernel remaining in \(V\)
has dimension \(\max(a-b,h_B)\).  At the same time the evaluation is
injective on the pure \(A\)-subspace.  Consequently the remaining
kernel projects injectively into \(V_B\).  Evaluation at the second
group of points cuts this scalar polynomial space with maximal rank.
Its final dimension is
\[
 \max\bigl(0,\max(a-b,h_B)-b\bigr)=\max(0,a-2b).
\]
Injectivity on the pure \(B\)-subspace is another nonempty open
condition on the second group, and can be imposed at the same time.
\end{proof}

Fix \(T=k[y_1,\ldots,y_m]\), set \(S=T[s,t]\), and identify
\(\Lambda=\{s=t=0\}\) with \(\mathbf P^{m-1}\).

\begin{lemma}[Restriction of a point ideal]
\label{lem:height-degeneration}
Let \(e\ge1\), \(C=\dim S_e\), \(M_e=\dim T_e\), and \(q=C-g\),
where \(0<g\le M_e\).  Suppose that the degree-\(e\) ideal component
of \(M_e-g\) general points of \(\Lambda\) has dimension \(g\) and
injective multiplication by \(T_1\).
For \(q\) general points \(X\) with \(s,t\ne0\), the space
\(G=I_X(e)\) has dimension \(g\); restriction \(G\to T_e\) is
injective, and its image \(\overline G\) has injective multiplication
\[
 \overline G\otimes T_1\longrightarrow T_{e+1}.
\]
\end{lemma}

\begin{proof}
Put \(r_0=C-M_e=\dim(s,t)_e\).  Retain \(r_0\) points with nonzero
normal coordinates at which evaluation on \((s,t)_e\) is an
isomorphism.  Put the remaining
\(q-r_0=M_e-g\) points on \(\Lambda\), in general position.
Given \(f\in T_e\) vanishing at the latter points, a unique element
of \((s,t)_e\) corrects its values at the retained points.
Thus restriction identifies the degree-\(e\) ideal of this
configuration with the ordinary point-ideal component specified in
the hypothesis.  This also proves independence of all \(q\) scalar
conditions in degree \(e\).

On the open set where those scalar conditions are independent, their
kernels form a vector bundle.  Injectivity of restriction and of its
product map are open rank conditions on this bundle.  They hold at
the configuration just constructed, and therefore on a nonempty
open set of configurations with both normal coordinates nonzero.
\end{proof}

Here is the interpolation statement needed for the attached
projections.  In particular, the projections of the points on a
slice need not be independent of the ideal defined by those points.

\begin{lemma}[Interpolation at attached projections]
\label{lem:attached-code}
Let \(H_A=\{t=0\}\), let \(D\ge2\), and put
\[
 L=N_{D-1}(m+1),\qquad M=N_{D-1}(m).
\]
Let \(A'\) consist of \(b\) general points of \(H_A\setminus\Lambda\),
where \(b\le M\) and \(b<L\).  Suppose multiplication on
\(W_A=I_{A'}(D-1)\) by \(k[H_A]_1\) is injective.  Set
\[
 U_A=\sum_{i=1}^m y_i\bigl(W_A|_\Lambda\bigr)\subset T_D.
\]
Then \(\dim U_A=m(L-b)\).  Let \(Z_2\subset\Lambda\) be a general
ordered set containing the projections of \(A'\), with all its
other points independently general relative to \(A'\).  Provided
\(\lvert Z_2\rvert\ge\dim U_A\), every subset of \(Z_2\) of
cardinality \(\dim U_A\) is unisolvent for \(U_A\).
Consequently, in
\[
 Q_A=k^{Z_2}/\operatorname{ev}_{Z_2}(U_A),
\]
every \(\dim Q_A\) coordinate classes form a basis.
\end{lemma}

\begin{proof}
The kernel of restriction from \(W_A\,k[H_A]_1\) to \(\Lambda\)
is exactly \(sW_A\).  Indeed a polynomial in this product space
which is divisible by \(s\) vanishes at \(A'\), and division by
\(s\), which does not vanish there, gives an element of \(W_A\).
The assumed product injection therefore gives
\(\dim U_A=(m+1)(L-b)-(L-b)=m(L-b)\).

We first show that \(U_A\) interpolates arbitrary values at the
projections of \(A'\).  Choose representatives in one affine chart.
For \(v\in k[H_A]_{D-2}\), there exists \(w_0\in T_{D-1}\) such that
\[
 w_0(y(a'))=-s(a')v(a')\qquad(a'\in A'),
\]
since \(b\le M\).  Hence \(w_0+sv\in W_A\).
Using this separately for \(v_1,\ldots,v_m\), the values of \(U_A\)
contain those of
\(-s\sum_i y_i v_i\) at \(A'\).  The polynomials
\(\sum_i y_i v_i\) constitute the degree-\((D-1)\) part of
the ideal \((y_1,\ldots,y_m)\) in \(k[H_A]\), a space of dimension
\(L-1\ge b\).  Its evaluation at general \(A'\) is onto, and
multiplication by the nonzero values of \(s\) preserves this property.

For any chosen subset of \(Z_2\) of size \(\dim U_A\), first impose
the rows which belong to these attached projections.  They are
independent by the preceding paragraph.  The remaining labels are
independently general relative to \(A'\), and their evaluations
successively cut the remaining scalar polynomial space.  This
proves unisolvence for that subset.  There are finitely many subsets,
so all these open conditions hold simultaneously.  The assertion
about coordinate classes follows by taking complementary subsets.
\end{proof}

\begin{lemma}[A first response in two normal directions]
\label{lem:two-normal-response}
Let \(A(\epsilon)\) be a matrix of regular functions near
\(\epsilon=0\), with kernel \(K\) and cokernel \(Q\) at zero.
Suppose \(Q=Q_A\oplus Q_B\), and that its induced first derivative is
\[
 J=\sum_z v_z e_z^A\otimes\alpha_z+
              u_z e_z^B\otimes\beta_z.
\]
Assume that each of the families \((\alpha_z)\) and \((\beta_z)\)
spans \(K^*\), and that in each target every subset of at most
\(\dim Q_A\), respectively \(\dim Q_B\), of the indicated coordinate
classes is independent.  There are choices of \(u_z,v_z\) for which
\(J\) has rank \(\min(\dim K,\dim Q)\).  For these choices
\(A(\epsilon)\) has maximal rank for general \(\epsilon\).
\end{lemma}

\begin{proof}
Write \(h=\min(\dim K,\dim Q)\), and choose \(h_A,h_B\) with
\(h_A+h_B=h\), \(h_A\le\dim Q_A\), and \(h_B\le\dim Q_B\).
Choose \(h_A\) independent members of the first source family.
Extend them to \(h\) independent functionals using the second
family.  Set the corresponding velocities equal to one and all
others to zero.  The selected target vectors are independent,
within each group by hypothesis and between groups by the direct
sum.  Thus \(J\) factors as a surjection onto \(k^h\) followed by
an injection into \(Q\), and has rank \(h\).

Lemma~\ref{lem:first-variation} now gives maximal rank of
\(A(\epsilon)\) for general \(\epsilon\).
\end{proof}

\subsection{The integral-trace transfer}

\begin{proposition}
\label{prop:integral-two-normal}
Let \(D\ge4\), \(n=m+2\), and \(m\ge D(D-1)\).  Suppose
\(E(m,D)\) is an integer and the degree-\(D\) ideal generation
statement holds in \(m\) variables.  If the ideal generation
statements in degrees \(D-1\) and \(D-2\) hold in every number
of variables, then the degree-\(D\) statement holds in \(n\)
variables.
\end{proposition}

\begin{proof}
It suffices to construct the two critical evaluation maps.
Put \(e=D-2\), and use the following dimensions:
\[
 \begin{gathered}
 F=N_D(m),\quad M=N_{D-1}(m),\quad L=N_{D-1}(m+1),\\
 C=N_e(n),\quad R=N_e(m+1),\quad M_e=N_e(m).
 \end{gathered}
\]
Pascal's identity and the consecutive binomial ratios give
\begin{equation}
\label{eq:two-normal-identities}
 \begin{gathered}
 N_D(n)-F=2L+C,\qquad N_{D-1}(n)=L+C,\\
 DF=mL,\qquad (m+1)C=(D-1)L,\\
 \frac LM=\frac{m+D-1}{m},\qquad
 \frac LR=\frac{m+D-1}{D-1}.
 \end{gathered}
\end{equation}
Take \(r=\lfloor E(n,D)\rfloor\) or \(\lceil E(n,D)\rceil\).
Set
\begin{equation}
\label{eq:integral-two-normal-counts}
 \begin{aligned}
 \Delta&=r-E(n,D),& p&=N_D(n)-r,\\
 p_2&=\frac{DF}{D+1},&
 p_1&=\frac{D(2L+C)}{D+1}-\Delta,\\
 b&=\left\lceil\frac{DL}{D+1}\right\rceil,&
 \theta&=b-\frac{DL}{D+1},\\
 q&=p_1-2b=\frac{DC}{D+1}-\Delta-2\theta,&
 g&=C-q=\frac C{D+1}+\Delta+2\theta .
 \end{aligned}
\end{equation}
All point counts are integers, \(\lvert\Delta\rvert<1\), and
\(0\le\theta<1\).

\emph{The numerical margins.}
We need the degree-\((D-1)\) injection for \(b\) points in \(m+1\)
variables and the degree-\(e\) injection for \(M_e-g\) points in
\(m\) variables.  The inequalities
\[
 R\le b\le M<L,\qquad L-b<\frac LD
\]
follow from \(m\ge D(D-1)\) and
\eqref{eq:two-normal-identities}; indeed \(b\ge DR\).
They put the first ideal component in its initial-degree cell
and on the injective side.

For the second component, direct cancellation of the binomial
coefficients gives
\begin{equation}
\label{eq:two-normal-margin}
 \frac{M_e}{D-1}-\frac C{D+1}
 =
 \frac{\prod_{j=2}^{e-1}(m+j)}{e!}
 \left(\frac{m(m+1)}{D-1}
 -\frac{(m+D-2)(m+D-1)}{D+1}\right).
\end{equation}
The empty product is one.  The numerator of the expression in
parentheses, over \(D^2-1\), is
\[
 2m\bigl(m-(D-1)(D-2)+1\bigr)-(D-1)^2(D-2).
\]
It is increasing for \(m\ge D(D-1)\), and its value at that
endpoint is \((D^2-1)(3D-2)\).  The prefactor in
\eqref{eq:two-normal-margin} is \(M_e/(m(m+1))\ge1/2\).
Consequently
\[
 \frac{M_e}{D-1}-\frac C{D+1}\ge\frac{3D-2}{2}\ge5,
 \qquad 0<g<\frac C{D+1}+3<\frac{M_e}{D-1}.
\]
The consecutive binomial ratio then gives
\(M_e-g\ge N_{e-1}(m)\).  Thus the second injection is also
available in its initial-degree cell.  In addition,
\begin{equation}
\label{eq:two-normal-pure-margin}
 (m+1)g<b.
\end{equation}
In fact the difference is greater than
\(L/(D+1)-3(m+1)\), which is positive because
\[
 C\ge N_2(n)>\frac{m^2}{2}
 \ge\frac{D^2(D-1)^2}{2}>3(D^2-1).
\]
We also have \(0<q<C\), \(q>C-M_e\), and \(p_2>p_1\).
For the last assertion,
\[
 p_2-p_1=\frac{(m-2D)L-DC}{D+1}+\Delta>0,
\]
since \(m-2D\ge4\), \(DC/L=D(D-1)/(m+1)<1\), and \(L>D+1\).
Finally
\begin{equation}
\label{eq:two-normal-trace-large}
 p_2\ge M,\qquad
 \frac{p_2}{M}=\frac{m+D-1}{D+1}\ge D-1.
\end{equation}

\emph{The marked family.}
Choose \(b\) points \(A'\) on \(H_A=\{t=0\}\) with \(s\ne0\),
\(b\) points \(B'\) on \(H_B=\{s=0\}\) with \(t\ne0\), and
\(q\) points \(X\) with \(s,t\ne0\).  Their projections to
\(\Lambda\) are required to be distinct.  Let \(Z_2\) consist
of these \(p_1\) projections and \(p_2-p_1\) further general
points of \(\Lambda\).  Put
\[
 Z=A'\cup B'\cup X\cup Z_2 .
\]
The parameter space is irreducible and dominates the space of
ordered \(p_2\)-tuples on \(\Lambda\): prescribe the projections
first and choose the normal coordinates freely.  Every rank
condition below is a nonempty open condition on this same
parameter space.  They can therefore be imposed simultaneously.
In proving that an individual condition is nonempty, we are
free to fix one group of points and vary the other groups.

Scalar evaluation at \(Z\) is onto in degree \(D\).  Interpolate
first on \(Z_2\) using \(T_D\), then on \(A'\) using
\(s\,k[H_A]_{D-1}\), and on \(B'\) using
\(t\,k[H_B]_{D-1}\).  These corrections are possible since \(b<L\)
and vanish on the preceding groups.  Finally \(stS_e\) corrects
the values on \(X\), since \(q<C\).  A linear form nonzero at
all the points gives the same assertion in degree \(D+1\).

\emph{The two slices.}
Apply Lemma~\ref{lem:attached-code} to \(A'\) and \(B'\).
The spaces \(U_A,U_B\subset T_D\) both have dimension \(m(L-b)\),
and their evaluations on \(Z_2\) are injective.  Their quotient
codes
\[
 Q_A=k^{Z_2}/\operatorname{ev}(U_A),\qquad
 Q_B=k^{Z_2}/\operatorname{ev}(U_B)
\]
have the common dimension
\begin{equation}
\label{eq:two-normal-code-dimension}
 c=p_2-m(L-b)=m\theta,
\end{equation}
and every \(c\) coordinate classes form a basis.

The trace evaluation for \(\Omega_\Lambda(D+1)\) is an
isomorphism by the hypothesis and the integral count.  We claim
that the slice evaluation for \(\Omega_{H_A}(D+1)\) at
\(A'\cup Z_2\) is injective.  Write a section as
\((F_1,\ldots,F_m,F_s)\).  Its tangential trace is zero, so
\(F_i=sw_i\); vanishing at \(A'\) gives \(w_i\in W_A\).
Euler's relation gives \(F_s=-\sum y_iw_i\).
The normal trace values vanish on \(Z_2\), and injectivity of
evaluation on \(U_A\) implies \(\sum y_iw_i\in sW_A\).
The resulting linear relation on \(W_A\) is zero by its product
injection.  Thus the section is zero.

The cokernel of this slice evaluation is precisely \(Q_A\).
Indeed first remove arbitrary tangential trace values by a trace
Euler section.  Then remove arbitrary values at \(A'\) by sections
\((sw_1,\ldots,sw_m,-\sum y_iw_i)\), interpolating the \(w_i\)
there.  The remaining representatives are scalar normal values
on \(Z_2\); those arising from sections zero at \(A'\) are exactly
\(\operatorname{ev}(U_A)\), up to sign.  The same argument
identifies the other slice cokernel with \(Q_B\).

\emph{The ambient kernel.}
By Lemma~\ref{lem:height-degeneration}, the space \(G=I_X(e)\)
has dimension \(g\), restricts injectively to \(T_e\), and its
restricted image has injective multiplication by \(T_1\).
Scalar independence also gives
\(\dim I_X(D-1)=L+C-q=L+g\).

Let \(A_0\) be ambient Euler evaluation on \(Z\).
The restriction of any section in its kernel to either slice
vanishes tangentially, by the slice injections just proved.
Its components therefore have the form
\begin{equation}
\label{eq:two-normal-axis-kernel}
 F_i=st a_i,\qquad F_s=t a_s,\qquad F_t=s a_t,\qquad
 \sum_i y_i a_i+a_s+a_t=0.
\end{equation}
At \(X\), this means \(a_i\in G\) and \(a_s\in I_X(D-1)\);
the Euler relation then gives \(a_t\in I_X(D-1)\).
The remaining conditions are \(a_t|_{A'}=0\) and
\(a_s|_{B'}=0\).

Consider the space of pairs of scalar polynomials obtained from
\begin{equation}
\label{eq:two-normal-pair-map}
 G^m\oplus I_X(D-1)\longrightarrow
 k[H_A]_{D-1}\oplus k[H_B]_{D-1},\qquad
 (a_i,a_s)\longmapsto
 \left((a_s+\sum y_i a_i)|_{H_A},\,a_s|_{H_B}\right).
\end{equation}
This map is injective.  If both outputs vanish, restriction to
\(\Lambda\) and the product injection on \(\overline G\) give
\(a_i=0\) for every \(i\).  Then \(a_s=stc_0\), with \(c_0\)
vanishing at \(X\).  The polynomial \(sc_0\in G\) restricts
to zero, so it too is zero.

The pair space has dimension \(L+(m+1)g\).  Its pure subspaces
both have dimension \((m+1)g\): zero second component means
\(a_s=sf\), \(f\in G\), while zero first component means
\(a_s+\sum y_i a_i=tf\), \(f\in G\).
By \eqref{eq:two-normal-pure-margin} and
Lemma~\ref{lem:two-group-evaluation}, imposing the \(A'\) and
\(B'\) evaluations leaves a kernel of dimension
\begin{equation}
\label{eq:integral-two-normal-kernel-dimension}
 \dim\ker A_0=\max(0,d),\qquad
 d=L+(m+1)g-2b=2m\theta+(m+1)\Delta .
\end{equation}
We impose also the injectivity of the two pure evaluations.

\emph{The first response.}
The source dimension minus target dimension of \(A_0\) is
\((m+1)\Delta\).  If \(d\le0\), it is already injective.
If \(d>0\) and \(c=0\), it is already surjective.
It remains to consider \(d,c>0\).  In that case
\eqref{eq:integral-two-normal-kernel-dimension} gives
\(\dim\operatorname{coker}A_0=2c\).
The natural map
\[
 \operatorname{coker}A_0\longrightarrow Q_A\oplus Q_B
\]
is onto.  To lift a pair of slice representatives, use the
trace Euler isomorphism to make their tangential trace values
agree.  Compatible slice values lift to ambient fiber values;
the two normal trace values are independent, and the values at
\(X\) can be chosen freely.  Since both spaces have dimension
\(2c\), this map is an isomorphism.

Write \(K=\ker A_0\), and use a superscript \(0\) for restriction
to \(\Lambda\).  Each map
\[
 K\longrightarrow T_{D-1},\qquad
 F\longmapsto a_s^0,\quad F\longmapsto a_t^0
\]
is injective.  For if \(a_s^0=0\), then
\(a_s|_{H_B}=th\) with \(h\in k[H_B]_e\).
It vanishes on \(B'\), and \(b\ge R\), so generality of \(B'\)
gives \(h=0\).  The pair \eqref{eq:two-normal-pair-map} is
therefore pure \(A\), and injectivity of its \(A'\) evaluation
gives \(F=0\).  The other map is treated symmetrically.
Since \(p_2\ge M\), scalar degree-\((D-1)\) evaluation on
\(Z_2\) is injective.  Thus each family of functionals
\((a_s^0(z))_{z\in Z_2}\) and \((a_t^0(z))_{z\in Z_2}\)
spans \(K^*\).

Move a trace point \(z\) by
\(s(z)=\epsilon u_z\), \(t(z)=\epsilon v_z\), keeping its
trace coordinates fixed, and leave \(A',B',X\) fixed.
Formula~\eqref{eq:two-normal-axis-kernel} shows that the
first derivative on kernel and cokernel is
\[
 J=\sum_{z\in Z_2}v_z e_z^A\otimes
             [F\mapsto a_s^0(z)]
   +u_z e_z^B\otimes[F\mapsto a_t^0(z)].
\]
The tangential components start in order \(\epsilon^2\).
The coordinate-code property and
Lemma~\ref{lem:two-normal-response} give a motion for which
nearby Euler evaluation has maximal rank.  Distinctness and
scalar postulation persist on an open set.  The Euler
identification then gives the required maximal-rank
multiplication map at the chosen critical count.
Both choices of \(r\) are covered, so the point-count reduction
proves the proposition.
\end{proof}

\section{The two-normal transfer with a fractional trace}
\label{sec:fractional-two-normal}

When the trace has a nonzero Euler kernel, attaching every residual
point to a trace point preserves that kernel.  We therefore leave one
residual projection free.  The extra point detects the trace kernel,
while the lower-degree interpolation estimates still control the
normal part of every relation.

\begin{proposition}\label{prop:fractional-two-normal}
Let \(D\geq4\), \(m\geq D(D-1)\), and \(n=m+2\).  Assume ideal
generation in degrees \(D-2\) and \(D-1\) in every dimension, and in
degree \(D\) for general points of \(\mathbf P^{m-1}\).  If
\(E(m,D)\notin\mathbf Z\), then ideal generation in degree \(D\)
holds for general points of \(\mathbf P^{n-1}\).
\end{proposition}

\begin{proof}
We prove maximal rank at each of the two critical counts.  Retain the
notation
\[
 \begin{gathered}
 T=k[y_1,\ldots,y_m],\qquad S=T[s,t],\qquad e=D-2,\\
 F=N_D(m),\quad M=N_{D-1}(m),\quad L=N_{D-1}(m+1),\\
 C=N_e(n),\qquad R=N_e(m+1),\qquad M_e=N_e(m).
 \end{gathered}
\]
In particular,
\begin{equation}\label{eq:fractional-binomial-identities}
 N_D(n)-F=2L+C,\qquad DF=mL,\qquad (m+1)C=(D-1)L.
\end{equation}
Write
\[
 r_2=\lceil E(m,D)\rceil,\quad
 \delta=r_2-E(m,D),\quad p_2=F-r_2.
\]
Thus \(0<\delta<1\).  The Euler evaluation on \(p_2\) general trace
points is surjective and its kernel has dimension
\(\kappa=(m-1)\delta\).
For either \(r=\lfloor E(n,D)\rfloor\) or
\(r=\lceil E(n,D)\rceil\), put
\[
 \Delta=r-E(n,D),\qquad
 p=N_D(n)-r,\qquad p_1=p-p_2,\qquad \sigma=(m+1)\Delta.
\]
The integer \(\sigma\) is the source dimension minus the target
dimension of the ambient Euler evaluation.

\smallskip
\noindent\emph{The numbers of residual points.}
Choose
\begin{equation}\label{eq:fractional-counts}
 \begin{gathered}
 b=\left\lceil\frac{DL}{D+1}+\frac{\delta}{m}\right\rceil+1,
 \qquad \theta=b-\frac{DL}{D+1},\qquad a=m\theta-\delta,\\
 q=p_1-2b,\qquad
 g=C-q=\frac{C}{D+1}-\delta+\Delta+2\theta .
 \end{gathered}
\end{equation}
If \(\eta\in[0,1)\) denotes the rounding error in the ceiling, then
\[
 \theta=1+\frac{\delta}{m}+\eta,\qquad
 a=m(1+\eta),\qquad m\leq a<2m.
\]
Consequently
\begin{equation}\label{eq:fractional-positive-kernel}
 d:=L+(m+1)g-2b=2a+\sigma-\kappa>0,
\end{equation}
because \(\sigma>-(m+1)\) and \(\kappa<m-1\).  The additional
one in the definition of \(b\) ensures this positivity.

Here are the bounds needed below:
\begin{equation}\label{eq:fractional-needed-bounds}
 \begin{gathered}
 R\leq b<M,\qquad L-b<\frac{L}{D},\qquad
 0<g+1<\frac{M_e}{D-1},\\
 b>(m+1)(g+1),\qquad 1<q<C,\\
 p_1-1\leq p_2,\qquad p_2\geq M.
 \end{gathered}
\end{equation}
We verify them explicitly.  First, the endpoint
\(m_0=D(D-1)\) has integral \(E(m_0,D)\).  Indeed,
\[
 D\binom{D^2-1}{D}=(D^2-1)\binom{D^2-2}{D-1},
\]
and \(D\) is coprime to \(D+1\).  We may therefore assume
\(m\geq m_0+1\geq13\); in particular \(D+1\leq m/2\).
Since \(\theta<2+\delta/m\) and \(|\Delta|<1\),
\[
 0<g<\frac{C}{D+1}+5,\qquad
 g+1<\frac{C}{D+1}+6.
\]
The margin for the preceding degree is
\begin{equation}\label{eq:fractional-margin}
 \frac{M_e}{D-1}-\frac{C}{D+1}
 =\frac{M_e}{m(m+1)}
 \left\{\frac{m(m+1)}{D-1}
       -\frac{(m+D-2)(m+D-1)}{D+1}\right\}.
\end{equation}
The expression in braces is increasing for \(m\geq m_0\), and
equals \(3D-2\) at \(m=m_0\); the factor preceding it is
nondecreasing and at least \(1/2\).  For \(D\geq5\) the margin is
therefore at least \((3D-2)/2>6\).  For \(D=4\) it is exactly
\[
 \frac{m^2-5m-9}{15}\geq\frac{19}{3}>6
 \qquad(m\geq13).
\]
This proves the bound for \(g+1\).  Its associated trace point
count is in the degree-\(e\) initial cell: for \(m\geq2\),
\[
 \frac{M_e}{e+1}\leq M_e-N_{e-1}(m).
\]

Next,
\[
 M-\frac{DL}{D+1}
 =\frac{M(m-m_0)}{m(D+1)}
 \geq\frac{(m+1)(m+2)}{6(D+1)}
 \geq\frac{(m+1)(m+2)}{3m}>4.
\]
Here \(M\geq N_3(m)\), while \(\theta<3\).  Hence \(b<M\).
The ratio \(L/R=(m+D-1)/(D-1)\) also gives \(b\geq DR\geq R\).
Thus \(b\) belongs to the degree-\((D-1)\) initial cell and
\(L-b\leq L/(D+1)<L/D\), as required for the lower-degree
injectivity hypothesis.

For the pure normal spaces, substitution in
\eqref{eq:fractional-counts} gives
\[
 b-(m+1)(g+1)>\frac{L}{D+1}-6m-4>0.
\]
For the second inequality use \(L\geq N_3(m+1)\) and
\(D+1\leq m/2\).  After multiplication by \(3m\), the resulting
lower bound has numerator
\(m^3-12m^2-m+6\), which is positive for \(m\geq13\).
Moreover,
\[
 q>\frac{DC}{D+1}-5\geq\frac{4C}{5}-5>1,
\]
since \(C\geq N_2(n)\geq120\); positivity of \(g\) gives \(q<C\).

Finally,
\[
 \begin{split}
 p_2-p_1+1
 &=\frac{(m-2D)L-DC}{D+1}-2\delta+\Delta+1\\
 &>\frac{L}{D+1}
       \left(m-2D-\frac{D(D-1)}{m+1}\right)-2>0.
 \end{split}
\]
Indeed, \(m-2D\geq D(D-3)\geq4\),
\(D(D-1)/(m+1)<1\), and \(L>D+1\).
Also
\[
 p_2=\frac{mL}{D+1}-\delta\geq(D-1)M-\delta\geq M.
\]
This completes \eqref{eq:fractional-needed-bounds}.
Both \(p_2\) and \(p_2+1\) lie in the degree-\(D\) trace cell;
the corresponding ideal dimensions are respectively the upper
and lower critical integers.  The same binomial ratio places
the two ambient critical counts in their degree-\(D\) cell.

\smallskip
\noindent\emph{The marked configuration and its slice evaluations.}
Set
\[
 \Lambda=\{s=t=0\},\qquad H_A=\{t=0\},\qquad H_B=\{s=0\}.
\]
Choose \(b\) general points \(A\) on \(H_A\setminus\Lambda\),
\(b\) general points \(B\) on \(H_B\setminus\Lambda\), and \(q\)
general points \(X\) with both \(s\) and \(t\) nonzero.  Every
point has nonzero \(y\)-coordinates.  Designate one point
\(x_*\in X\), and let \(y_*\in\Lambda\) be its projection.
The trace set \(Z_2\) contains the distinct projections of
\(A\), \(B\), and \(X\setminus\{x_*\}\), together with enough
additional general points to have cardinality \(p_2\).
The inequality \(p_1-1\leq p_2\) makes this possible.  The
projection \(y_*\) is general independently of the ordered
trace set.  Write
\[
 Z=Z_2\cup A\cup B\cup X.
\]

These choices form an irreducible parameter space.  Its map to
the ordered pairs \((Z_2,y_*)\) is dominant: the trace projections
may be prescribed first, and all normal coordinates then vary
freely.  We impose below finitely many nonempty rank-open
conditions on this space.  In particular, all uses of general
points refer to a common choice of \(Z\).

Let
\[
 \mathcal T=\ker\!\left(
 H^0(\Lambda,\Omega_\Lambda(D+1))
 \longrightarrow
 H^0(Z_2,\Omega_\Lambda(D+1)|_{Z_2})\right).
\]
The trace hypothesis gives \(\dim\mathcal T=\kappa\) and
surjectivity of this evaluation.  A section
\(\tau=(\tau_i(y))\in\mathcal T\) extends to
\((\tau_i(y),0,0)\) in the ambient Euler bundle.  This extension
vanishes on both \(A\) and \(B\), because their projections
belong to \(Z_2\).

On \(H_A\), put \(W_A=I_A(D-1)\) and
\[
 U_A=\sum_{i=1}^m y_i(W_A|_\Lambda)\subset T_D;
\]
define \(W_B,U_B\) similarly.  The preceding degree gives
injective multiplication on \(W_A\) and \(W_B\).
Lemma~\ref{lem:attached-code} applies, since \(b<M\).  It gives
\(\dim U_A=\dim U_B=m(L-b)\), and evaluation on every subset
of \(m(L-b)\) trace labels is an isomorphism.

The kernel of the slice Euler evaluation on \(Z_2\cup A\) is
exactly the extended space \(\mathcal T\).  Indeed, restrict a
slice kernel section to its tangent trace component and subtract
the corresponding extension of \(\tau\).  Its tangent trace
components now vanish as polynomials.  The remaining calculation
is the one used in the integral case: divide those components
by \(s\), use injectivity of \(U_A\) on \(Z_2\), and then use
injectivity of linear multiplication on \(W_A\).  The remainder
is zero.  The same argument holds on \(H_B\).

The scalar descriptions of the slice cokernels are consequently
\begin{equation}\label{eq:fractional-slice-cokernels}
 Q_A=k^{Z_2}/\operatorname{ev}_{Z_2}(U_A),\qquad
 Q_B=k^{Z_2}/\operatorname{ev}_{Z_2}(U_B),
 \qquad \dim Q_A=\dim Q_B=a.
\end{equation}
To see the cokernel description, first remove the tangent
trace values by a trace Euler section, and then remove the
values at \(A\) by a section whose tangent components are
divisible by \(s\).  The remaining scalar trace values are
taken modulo \(U_A\).  The possible ambiguity from \(\mathcal T\)
contributes zero, because its displayed extension vanishes
at \(A\).  This proves \eqref{eq:fractional-slice-cokernels};
the argument on \(B\) is identical.  The interpolation statement
for \(U_A,U_B\) says that every \(a\) coordinate classes form a
basis of the corresponding \(Q_A,Q_B\).

\smallskip
\noindent\emph{Surjectivity of the normal part at \(X\).}
Consider the space \(V\) of Euler sections
\begin{equation}\label{eq:fractional-axis-form}
 (st a_1,\ldots,st a_m,t a_s,s a_t),
 \qquad \sum_i y_i a_i+a_s+a_t=0,
\end{equation}
that vanish at \(A\cup B\).  Here \(a_i\in S_e\) and
\(a_s,a_t\in S_{D-1}\).  Before imposing \(A,B\), the free
parameters are \((a_1,\ldots,a_m,a_s)\), so their dimension is
\((m+1)C+L\).  The remaining conditions are
\[
 (a_s+\textstyle\sum_i y_i a_i)|_A=0,\qquad a_s|_B=0.
\]
The map to the two complete slice polynomial spaces is onto.
For any prescribed pair, choose \(a_s\) with the desired
restriction on \(H_B\); the difference of the desired
restriction on \(H_A\) and \(a_s|_{H_A}\) lies in the ideal
\((y_1,\ldots,y_m)\), apart from its possible pure \(s\)-term,
which can first be incorporated in \(a_s\).
The remaining difference is \(\sum y_i a_i\).
Thus the \(2b\) scalar conditions are independent, and
\[
 \dim V=(m+1)C+L-2b.
\]

Put \(G=I_X(e)\).  The height degeneration of
Lemma~\ref{lem:height-degeneration}, applied also to
\(\widetilde G=I_{X\setminus\{x_*\}}(e)\), gives
\begin{equation}\label{eq:fractional-height-ranks}
 \begin{gathered}
 \dim G=g,\qquad\dim\widetilde G=g+1,\\
 \widetilde G\longrightarrow T_e\ \text{injective},\qquad
 (\widetilde G|_\Lambda)\otimes T_1\longrightarrow T_{e+1}
 \ \text{injective}.
 \end{gathered}
\end{equation}
The numerical hypothesis is \(g+1<M_e/(e+1)\), already
proved above, and the required ordinary point ideal is in
its initial cell.
The same restriction and multiplication injections hold
for the subspace \(G\).

The kernel of evaluation \(V\to\bigoplus_{x\in X}
\Omega_{\mathbf P^{n-1}}(D+1)|_x\) is described by
\[
 (a_i)\in G^m,\qquad a_s\in I_X(D-1),
\]
subject to the two scalar conditions at \(A,B\).
As in the integral case, the associated polynomial-pair space
\[
 (a_i,a_s)\longmapsto
 \left((a_s+\textstyle\sum_i y_i a_i)|_{H_A},\,
                         a_s|_{H_B}\right)
\]
has dimension \(L+(m+1)g\), and each of its pure-side
subspaces has dimension \((m+1)g\).
Its parametrization is injective by
\eqref{eq:fractional-height-ranks}: vanishing of both outputs
first forces all \(a_i=0\) on restriction to \(\Lambda\),
then makes \(a_s\) divisible by \(st\), and restriction
injectivity for \(G\) kills the remaining factor.
Lemma~\ref{lem:two-group-evaluation} and
\(b>(m+1)g\) now give kernel dimension
\[
 L+(m+1)g-2b=d>0.
\]
It follows that this evaluation on \(X\) is surjective, because
\[
 \dim V-d=(m+1)(C-g)=(m+1)q
\]
is its target dimension.

Every ambient kernel section has a unique decomposition into
an extended \(\tau\in\mathcal T\) and a section of the form
\eqref{eq:fractional-axis-form}.  Surjectivity just proved
allows us to compensate the values of every \(\tau\) at \(X\).
Thus, if \(K\) is the full Euler kernel on \(Z\),
\[
 \dim K=\kappa+d=2a+\sigma.
\]
Its cokernel has dimension \(2a\).
Restriction to the two slices gives a surjection from this
cokernel to \(Q_A\oplus Q_B\): tangent trace representatives
can be aligned using surjectivity of the trace evaluation,
and the two normal trace values are independent.  The
dimensions agree, so
\begin{equation}\label{eq:fractional-ambient-cokernel}
 \operatorname{coker}(\operatorname{ev}_Z)
 \simeq Q_A\oplus Q_B.
\end{equation}

\smallskip
\noindent\emph{The free projection detects the trace kernel.}
We show that each of the two maps
\begin{equation}\label{eq:fractional-scalar-detection}
 K\longrightarrow T_{D-1},\qquad
 F\longmapsto a_s|_\Lambda,\quad
 \text{respectively }F\longmapsto a_t|_\Lambda,
\end{equation}
is injective.
At every point of \(X\setminus\{x_*\}\), the extension of
\(\tau\) vanishes by attachment.  Hence all \(a_i\) lie in
\(\widetilde G\).  Its normal components vanish everywhere,
so \(a_s\) and \(a_t\) vanish at all of \(X\).

Suppose \(a_s|_\Lambda=0\).  On \(H_B\), write
\(a_s=t h_B\), with \(\deg h_B=e\).  Since \(t\ne0\) on
\(B\), the polynomial \(h_B\) vanishes there.  The bound
\(b\geq R\) and general scalar interpolation force \(h_B=0\).
Thus \(a_s\) vanishes identically on \(H_B\), so
\(a_s=s h\) in \(S\).  As \(s\ne0\) on \(X\), we have
\(h\in G\subset\widetilde G\).

The condition at \(A\) is now
\[
 \left(\sum_i y_i a_i+s h\right)|_A=0.
\]
The polynomial space on \(H_A\) parametrized by
\((a_1,\ldots,a_m,h)\in\widetilde G^{m+1}\) has dimension
\((m+1)(g+1)\).  Indeed, if its polynomial is zero, restriction
to \(\Lambda\) and \eqref{eq:fractional-height-ranks} give
all \(a_i=0\).  Then \(h|_{H_A}=0\), hence \(h|_\Lambda=0\);
restriction injectivity for \(\widetilde G\) gives \(h=0\).
General scalar
evaluation at the \(b>(m+1)(g+1)\) points of \(A\) is injective
on this space.  It follows that all \(a_i,h\), and hence
the whole normal section, vanish.

Only \(\tau\) remains.  Its vanishing at \(x_*\) says that
\(\tau(y_*)=0\).  The trace set \(Z_2\cup\{y_*\}\) has ideal
dimension
\[
 r_2-1=\lfloor E(m,D)\rfloor.
\]
The injective trace edge therefore gives \(\tau=0\).
This proves the first injection in
\eqref{eq:fractional-scalar-detection}; interchanging \(A,s\)
with \(B,t\) proves the second.

The scalar rank conditions in this argument can all be
imposed on the same marked family.  For example, fix
\(X\setminus\{x_*\}\) satisfying
\eqref{eq:fractional-height-ranks}, and then choose \(A\)
and \(B\) to give the required scalar injections.  These
are nonempty opens on the full parameter space.  The
trace conditions for \(Z_2\) and \(Z_2\cup\{y_*\}\) are
nonempty opens under its dominant map to \((Z_2,y_*)\).
Their intersection with the other rank opens is nonempty.
In particular, no independence of an attached point from
its own projection is required.

\smallskip
\noindent\emph{Normal motion and maximal rank.}
Move the original trace points, keeping their \(y\)-coordinates
fixed, by
\[
 s(z)=\varepsilon u_z,\qquad t(z)=\varepsilon v_z
 \qquad(z\in Z_2),
\]
and keep \(A,B,X\) fixed.  The extension of \(\tau\) has
zero derivative in these directions.  The first derivative
of \eqref{eq:fractional-axis-form}, followed by
\eqref{eq:fractional-ambient-cokernel}, is therefore
\begin{equation}\label{eq:fractional-first-response}
 J=\sum_{z\in Z_2}v_z e_z^A\otimes
        [F\mapsto a_s|_\Lambda(z)]
   +\sum_{z\in Z_2}u_z e_z^B\otimes
        [F\mapsto a_t|_\Lambda(z)].
\end{equation}
Each family of source functionals spans \(K^*\), by
\eqref{eq:fractional-scalar-detection} and \(p_2\geq M\).
Every \(a\) coordinate classes in either target form a
basis. Lemma~\ref{lem:two-normal-response} therefore gives a
choice of normal velocities for which \(J\) has maximal rank,
and the deformed Euler evaluation has the required rank at
the chosen critical count.

For completeness, \(Z\) has independent degree-\(D\) scalar
evaluation.  Interpolate its trace values in \(T_D\), then
correct the values at \(A\) and \(B\) separately with \(s\)
and \(t\) times slice forms of degree \(D-1\).  Finally
correct the values at \(X\) with \(stS_e\); evaluation of
\(S_e\) at \(X\) is onto because \(q<C\) and \(X\) is general.
A linear form avoiding \(Z\) gives degree-\((D+1)\)
independence as well.  These properties and distinctness
persist under the deformation.  The Euler criterion
identifies the resulting maximal rank with that of the
point-ideal multiplication map.  Doing this at the two
critical counts, followed by point addition and deletion,
proves the proposition.
\end{proof}

\section{The degree and dimension induction}\label{sec:induction}

\subsection{The range covered by one hyperplane}

\begin{proposition}\label{prop:small-dimension-range}
Let $D\geq4$, and suppose that the ideal generation statement holds in
degrees $D-1$ and $D-2$ for every number of variables.  Then it holds
in degree $D$ for
\[
                 2\leq n\leq D(D-1)+1.
\]
\end{proposition}
\begin{proof}
We use induction on $n$ at fixed degree $D$. The case $n=2$ follows
from the principal ideal description on $\mathbf P^1$, and $n=3$
from Lemma~\ref{lem:plane-base}. Thus the same-degree trace
statement is available whenever an integral or fractional transfer is
applied below.

When $E(n-1,D)$ is integral, the
integral transfer asks for injectivity at residual dimension
\[
       \left\lceil\frac{N_{D-1}(n)}{D+1}\right\rceil.
\]
For $n\geq4$,
\[
 \frac{N_{D-1}(n)}{D(D+1)}
 \geq\frac{N_{D-1}(4)}{D(D+1)}
 =\frac{D+2}{6}\geq1.
\]
Consequently the required integer is at most
$N_{D-1}(n)/D=E(n,D-1)$.  The preceding-degree hypothesis gives
injectivity.  This residual lies in the ordinary scalar postulation
cell, since $E(n,D-1)\leq N_{D-1}(n-1)$.

For $D=4$, the only fractional trace edges in the range $4\le n\le13$
are $n=7,12$: the integer $\binom{n+2}{4}$ is divisible by $5$
unless $n\equiv2\pmod5$. The parameters of
Proposition~\ref{prop:fractional-trace} are
\[
\begin{array}{c|rrrrrrrr}
 n&\tau&D_1&q_1&b_1&b_0&a=a'&\rho_I=\rho_S&k=\tau+q_1\\ \hline
 7 &25&84&16&4&4&0&3&41\\
 12&200&143&14&3&8&0&2&214
\end{array}
\]
Both rows have $D_1\ge0$ and $k\ge(n-1)\rho_S$.
The three auxiliary counts are $41,42,43$ in the cubic point
interval $[N_2(6),N_3(6)-1]=[21,55]$, and $214,215,216$ in
$[N_2(11),N_3(11)-1]=[66,285]$, respectively.
The residual quadratic ideal dimensions are $3$ and $2$, below
$E(7,2)=28/3$ and $E(12,2)=26$. Their point counts are $25$ and
$76$, in the quadratic initial-degree intervals; in particular
$1\le\rho_I=\rho_S\le N_2(n-1)$.
Thus the two preceding-degree hypotheses and the smaller
same-degree trace supply every hypothesis of the fractional
transfer. Together with the integral steps, this proves the
proposition for $D=4$.

Assume henceforth that $D\ge5$. We first treat fractional trace edges
with $n\ge5$. Use the notation
$b_0,\tau,D_1,q_1,b_1,a,a',\rho_I,\rho_S$ of the fractional transfer,
and put
\[
 \kappa=\frac{(n+D-1)(n+D-2)}{D(D+1)},
 \qquad c=D(D-1)+1-n.
\]
The identity
\begin{equation}\label{eq:small-range-capacity}
 D_1=N_{D-1}(n-1)(n-1-\kappa)
     =\frac{N_{D-1}(n-1)(n-2)c}{D(D+1)}
\end{equation}
shows that $D_1\geq0$ throughout the asserted range.

The scalar-row budget follows from
\[
 (n-1)\rho_S=q_1+n-1-b_1+a'\leq q_1+2n-3
 \quad\hbox{and}\quad \tau\geq2n-3.
\]
For the latter inequality, monotonicity in $D$ gives
\[
 E(n-1,D)\geq E(n-1,4)=\frac15\binom{n+2}{4}.
\]
At $n=5$ this equals $2n-3=7$, and its increment as $n$ increases
is $\binom{n+2}{3}/5>2$.

The residual dimension is strictly below its critical value.
Indeed, the definitions and $0\leq a'\leq n-2$ give
\begin{align*}
 \rho_S
 &<E(n,D-2)\frac{n-1-\kappa}{n-2}+2\\
 &=E(n,D-2)-E(n,D-2)\frac{\kappa-1}{n-2}+2.
\end{align*}
Here
\[
 \frac{\kappa-1}{n-2}
   =\frac{2D+n-1}{D(D+1)}\geq\frac2{D+1},
 \qquad
 E(n,D-2)\geq E(5,D-2)
   =\frac{D(D+1)(D+2)}{24}\geq D+1.
\]
It follows that $\rho_S<E(n,D-2)$.  The degree-$(D-2)$ hypothesis
therefore supplies residual injectivity, once positivity is checked.

At the upper endpoint $n=D(D-1)+1$, the trace edge is integral.
To see this, write
\[
 D\binom{D^2-1}{D}
   =(D^2-1)\binom{D^2-2}{D-1}.
\]
The right side is divisible by $D+1$, and $\gcd(D,D+1)=1$.
Thus a fractional edge has $c\geq1$.  We claim that
\begin{equation}\label{eq:small-range-positive}
       N_{D-1}(n-1)c\geq D(D+1)(n-2),
       \qquad q_1\geq n-2.
\end{equation}
The second assertion follows from the first and
\eqref{eq:small-range-capacity}.  If $5\leq n\leq D+2$, the ratio
$N_{D-1}(n-1)/(n-2)$ increases with $n$, so
\[
 \frac{N_{D-1}(n-1)c}{n-2}
 \geq\frac{D(D+1)(D+2)}{18}(D^2-2D-1)
 \geq D(D+1).
\]
If $n\geq D+3$, use $c\geq1$ and
$N_{D-1}(n-1)\geq\binom{n+2}{4}$.  The ratio
$\binom{n+2}{4}/(n-2)$ increases with $n$.  At $n=D+3$ the required
inequality is
$\binom{D+5}{4}\geq D(D+1)^2$; after multiplication by $24$, its
difference is
\[
 (D-5)^4+10(D-5)^3+23(D-5)^2+110(D-5)+720>0.
\]
This proves \eqref{eq:small-range-positive}.  Since
$a\leq n-2$ and $b_1\leq n-3$,
\[
 (n-1)\rho_I=q_1+n-1-a-b_1\geq2.
\]
Both residual dimensions are therefore positive integers, and
$\rho_I\leq\rho_S<E(n,D-2)$.  Also
$E(n,D-2)\leq N_{D-2}(n-1)$, which gives the required scalar cell
and the vanishing in the preceding degree.

It remains to check the three auxiliary trace counts.  Set
$k=\tau+q_1$ and $r'=N_{D-1}(n-1)-k$.  The exact identity
\[
 r'-E(n-1,D-1)=1+\frac{b_1-b_0}{n-2}
\]
places $r'$ strictly between $E(n-1,D-1)$ and
$E(n-1,D-1)+2$.  Moreover,
\[
 E(n-1,D-1)\geq E(4,4)=7,
 \qquad
 E(n-1,D-1)\leq\tfrac12N_{D-1}(n-2).
\]
The last inequality is equivalent to $(D-2)(n-4)\geq2$.
Since $N_{D-1}(n-2)\geq15$, all three integers
$r',r'-1,r'-2$ lie between $1$ and $N_{D-1}(n-2)$.
Equivalently, $k,k+1,k+2$ lie in the required point cell.
Every hypothesis of the fractional transfer is now satisfied.

For completeness, consider $n=4$.  A fractional trace edge occurs
exactly when $D$ is odd.  For odd $D\geq7$, direct substitution gives
\[
 \begin{gathered}
 b_0=b_1=1,\qquad
 \tau=\frac{D+1}{2},\qquad
 D_1=D^2-D-3,\qquad q_1=\frac{D^2-D-4}{2},\\
 \rho_I=\frac{D(D-1)}6-\frac a3,
 \qquad
 \rho_S=\frac{D(D-1)}6+\frac{a'}3,
 \end{gathered}
\]
where $(a,a')$ is either $(0,0)$ or $(1,2)$.
Thus $\rho_I\geq1$, and
\[
 \rho_S<E(4,D-2)=\frac{D(D+1)}6.
\]
The scalar-row budget reduces to
$\tau\geq2+a'$, which holds for $D\geq7$.
The three auxiliary ideal dimensions are
$(D+3)/2,(D+1)/2,(D-1)/2$; they all lie in $[1,D]$.
The fractional transfer applies.  The only remaining case is
$(n,D)=(4,5)$.  Apply the ordinary splitting lemmas with residual
dimension $r_1=6$ and trace dimensions $r_2=3$ and $r_2=4$,
respectively.  The residual is injective because
$6\leq E(4,4)=7$, while
\[
 3\cdot6+3=21=N_5(3),\qquad 3\cdot6+4\geq N_5(3).
\]
The resulting dimensions $9$ and $10$ are precisely the two critical
dimensions in degree five.  This completes the proof for $D\geq5$.

\end{proof}

\subsection{Completion of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:igc}]
The quadratic and cubic cases are Theorems~\ref{thm:quadratic-column}
and \ref{thm:cubic}. For $D\ge4$, assume that the statement holds in
degrees $D-1$ and $D-2$ for every number of variables.
Proposition~\ref{prop:small-dimension-range} proves the degree-$D$
statement for $n\le D(D-1)+1$.

Proceed by induction on $n$ beyond this range. Put $m=n-2$; then
$m\ge D(D-1)$, and the degree-$D$ statement in $m$ variables is
already known. If $E(m,D)$ is integral, apply
Proposition~\ref{prop:integral-two-normal}; otherwise apply
Proposition~\ref{prop:fractional-two-normal}.
Their two lower-degree hypotheses are precisely the induction assumptions.
In both cases the two critical counts in $n$ variables have maximal
rank. Lemma~\ref{lem:critical-counts} gives every point count in the
initial-degree interval. This completes the induction on $n$ and
then on $D$.
\end{proof}

\appendix
\section{The quadratic case}\label{sec:quadratic}

We prove the initial degree needed for the induction.
The only previously established finite-dimensional input is the theorem
of Fr\"oberg and L\"ofwall \cite[Theorem~6.2]{FL02}: the Ideal Generation
Conjecture holds for quadrics through general points in projective
dimension at most \(20\). We use it only when \(n\leq12\).

\begin{theorem}\label{thm:quadratic-column}
For every \(n\geq2\) and \(n\leq p<N_2(n)\), the multiplication map
\[
 I_Z(2)\otimes k[x_1,\ldots,x_n]_1\longrightarrow I_Z(3)
\]
has maximal rank for a general set of \(p\) points in
\(\mathbf P^{n-1}\).
\end{theorem}

We use two elementary constructions, according to the residue of \(n\)
modulo three. Throughout this section \(E(n,2)=n(n+1)/6\).

\subsection{Cones over a trace}

Write \(S=T[s_1,\ldots,s_c]\), where \(T=k[y_1,\ldots,y_m]\),
\(n=m+c\), and put \(P=(s_1,\ldots,s_c)\).
Let \(Z_2\subset\mathbf P^{m-1}=V(P)\) be a trace set, and let \(Z_1\)
consist of points \((\sigma_z;\mu_z y_z)\), where \(\sigma_z\ne0\),
\(\mu_z\ne0\), and \([y_z]\in Z_2\). Repeated projected supports are
allowed. Set
\[
 K=P_2\cap I_{Z_1}(2),\qquad
 V=I_{Z_2,T}(2),\qquad M=P_3\cap I_{Z_1}(3).
\]
Assume that the evaluations on \(P_2\) and \(T_2\) have full row rank.
Every pure trace form vanishing on \(Z_2\) also vanishes on \(Z_1\).
Separating the pure trace part of a polynomial therefore gives
\[
 I_{Z_1\cup Z_2}(j)=I_{Z_2,T}(j)\oplus
                 \bigl(P_j\cap I_{Z_1}(j)\bigr),\qquad j=2,3.
\]
In these decompositions multiplication is the direct sum of trace
multiplication and
\begin{equation}\label{eq:quad-middle}
 \mu_M:(K\otimes S_1)\oplus
        \bigl(V\otimes\langle s_1,\ldots,s_c\rangle\bigr)
       \longrightarrow M.
\end{equation}

It suffices to construct a trace configuration for which the second
map has the desired rank. Indeed the space of marked cone configurations,
with a fixed assignment of projected supports to trace labels, is
irreducible and dominates the space of ordered trace configurations.
Full evaluation rank and the desired rank of \(\mu_M\) are open
conditions. Their nonempty open set consequently meets the pullback of
the nonempty open set where the inductive trace theorem holds. This
argument allows the trace used in an explicit calculation to be special.

\subsection{A two-normal interpolation construction}

Let \(c=2\), write the normal coordinates as \(s,t\), and split the
trace variables into \(y_1,\ldots,y_h,z_1,\ldots,z_l\), where \(h\geq2\)
is even, \(l\geq2\), and \(m=h+l\). Put
\(\pi_a=e_{2a-1}+e_{2a}\).
Choose \(N_2(h)\) base points imposing independent conditions on quadrics in
\(\mathbf P\langle y_1,\ldots,y_h\rangle\), including the coordinate
points and all \(\pi_a\). For example, the coordinate points and the
points \(e_i+e_j\), \(i<j\), have this property. In each layer add
\[
 e_{z_j},\qquad \pi_a+e_{z_j}\quad(1\leq a\leq h/2).
\]
Call the resulting set \(Z_f\); thus
\[
 p_f=|Z_f|=N_2(h)+l(h/2+1).
\]
The designated cone supports are the \(h\) base coordinate points and
the two points \(e_{z_j},\pi_1+e_{z_j}\) in each layer. There are
\(p_1=h+2l=2m-h\) supports.

Over \(e_i\) choose normal direction \((c_i,-1)\), with the \(c_i\)
distinct and nonzero. In each layer choose two independent normal
directions. Choose nonzero cone heights. The mixed evaluation equations
have independent rows: the base equations use separate coordinates,
and each new layer adds an invertible two-by-two system. Hence
\[
 K\longrightarrow \operatorname{Sym}^2\langle s,t\rangle
 \quad\hbox{is onto},\qquad
 K_{00}:=\ker(K\longrightarrow\operatorname{Sym}^2\langle s,t\rangle)
 \quad\hbox{has dimension }h.
 \tag{\(\ast\)}
 \label{eq:quad-qmap}
\]
Write a basis of \(K_{00}\) as
\[
 H_i=s\kappa_i^1+t\kappa_i^2,\qquad
 \kappa_i=(\kappa_i^1,\kappa_i^2)
          =y_i(1,c_i)+\text{layer terms}.
\]
Since the noncoordinate layer supports use only \(\pi_1\), the layer
terms vanish for \(i\geq3\).

Let
\[
 \mathcal A=\{(A,B)\in T_2^{\oplus2}:
                \sigma_z\cdot(A,B)(y_z)=0
                \text{ at every designated support}\}.
\]
Put
\[
 \mathcal U=\sum_{i=1}^h\kappa_iT_1,\qquad I_f=I_{Z_f,T}(2).
\]
We claim that
\begin{equation}\label{eq:quad-flag}
 \mathcal A=\mathcal U\oplus I_f^{\oplus2},\qquad
 \dim\mathcal U=hm.
\end{equation}
On the base, the map
\[
 (\ell_i)\longmapsto
 \left(\sum y_i\ell_i,\sum c_i y_i\ell_i\right)
\]
is injective: the coefficients of \(y_i^2\) vanish, and the two equations
for \(y_iy_j\) force both coefficients to vanish because \(c_i\ne c_j\).
Its image is exactly the space satisfying the base support equations,
by dimension.

Inductively add a layer. Restriction, setting the new variable \(z_j\)
equal to zero, identifies the new mixed residual space with the old one.
At the layer points the allowed values of
\(\sum\lambda_i\kappa_i\) have total dimension \(h\), and evaluation is
injective. Here the two designated supports have one-dimensional
fibres cut out by their normal equations, and the \(h/2-1\) remaining
points have unrestricted two-dimensional fibres.
In fact, vanishing at \(e_{z_j}\) first kills the layer
correction; vanishing at every \(\pi_a+e_{z_j}\) then gives
\[
 \lambda_{2a-1}+\lambda_{2a}
 =c_{2a-1}\lambda_{2a-1}+c_{2a}\lambda_{2a}=0,
\]
so all \(\lambda_i\) vanish. This evaluation is therefore bijective.
After lifting a decomposition from the preceding layers, its error is
divisible by \(z_j\); the preceding bijectivity supplies the required
mixed correction. The layer points impose independent scalar conditions
because their underlying vectors
\(e_{z_j},\pi_1,\ldots,\pi_{h/2}\) are independent.
This proves the sum assertion. Injectivity of
\(K_{00}\otimes T_1\to T_2^2\) follows by restriction and induction:
the remaining coefficient forms are multiples of \(z_j\), and linear
independence of the \(\kappa_i\) kills them.
Finally,
\[
 hm+2(N_2(m)-p_f)=2N_2(m)-p_1=\dim\mathcal A,
\]
so the sum is direct.

Choose lifts
\[
 K_1=s^2+sU_1+tV_1,\quad
 K_2=st+sU_2+tV_2,\quad
 K_3=t^2+sU_3+tV_3
\]
in \(K\). They may be normalized so that the \(U_j\) contain only
layer variables. Define
\[
 \mathcal W=\{(A,B):sA+tB\in K S_1\},\qquad
 \mathcal W'=\mathcal W\cap I_f^{\oplus2},
 \qquad
 \Omega=\{(k_s,k_t)\in K^2:s\mathfrak q(k_s)+t\mathfrak q(k_t)=0\},
\]
where \(\mathfrak q\) takes the pure normal quadratic part.
Since \(\mathfrak q\) is onto, \(\dim\Omega=2h+2\).
If \(k_s=Q_s+su_s+tv_s\) and \(k_t=Q_t+su_t+tv_t\), the polynomial
\begin{equation}\label{eq:quad-elimination}
 -K_1u_s-K_2(v_s+u_t)-K_3v_t+sk_s+tk_t
\end{equation}
has only normal degree one. Let \(\phi(k_s,k_t)\) be its coefficient
pair, and let \(\pi:\mathcal A\to I_f^{\oplus2}\) be the projection in
\eqref{eq:quad-flag}. Eliminating normal degrees three and two shows
that
\[
 \mathcal W=\mathcal U+\phi(\Omega),\qquad
 \mathcal W'=\pi\phi(\Omega),\qquad \dim\mathcal W'\leq2h+2.
\]

\begin{lemma}\label{lem:quad-pair-interpolation}
The cone parameters can be chosen so that \(\dim\mathcal W'=2h+2\)
and evaluation \(\mathcal W'\longrightarrow(k^2)^{h+1}\) is an
isomorphism at the \(h+1\)
points
\begin{equation}\label{eq:quad-extra}
 e_{y_1}+e_{z_1},\quad e_{y_1}+e_{z_2},\quad
 e_{z_1}+e_{z_2},\quad
 e_{y_{2a-1}}+e_{z_j}\quad(2\leq a\leq h/2,\ j=1,2).
\end{equation}
These points impose independent scalar conditions on \(I_f\).
\end{lemma}

\begin{proof}
First restrict to \(y_1,y_2,z_1,z_2,s,t\).
The seven trace points in this subspace have quadratic ideal
\[
 I_{f,c}=\langle
 (y_1-y_2)z_1,\ (y_1-y_2)z_2,\ z_1z_2\rangle.
\]
Restriction commutes with the projection \(\pi\):
it maps \(\mathcal U\) onto its core counterpart, while the restriction
of a form in \(I_f\) vanishes on the core flag. It also maps \(K\) and
\(\Omega\) onto the corresponding core spaces.

We use the following direct calculation. If \(N\) points are linearly
independent in \(\mathbf P^{N-1}\), with pairwise distinct normal
directions \(s:t\), then
\[
 ((s,t)_2\cap I_Z)\otimes S_1
       \longrightarrow (s,t)_3\cap I_Z
\]
is bijective. Put the points at the coordinate vectors, and write
\(s=\sum a_ix_i\), \(t=\sum b_ix_i\).
The quadrics \(w_i=x_i(b_is-a_it)\) span the residual space, with the
single relation \(\sum w_i=0\).
If \(\sum\ell_iw_i=0\), the coefficient of \(x_i^2x_j\) shows that
the \(i\)-th coefficients of \(\ell_i\) and \(\ell_j\) agree, since
\(b_ia_j-a_ib_j\ne0\). Thus all \(\ell_i\) agree, and the relation is
the indicated redundant-generator relation. The dimensions of source
and target are both \(N(N-1)\).

For the six core cone points use, in order, the trace supports
\[
 Y_1=e_{y_1},\quad Y_2=e_{y_2},\quad Y_3=e_{z_1},\quad
 Y_4=e_{y_1}+e_{y_2}+e_{z_1},\quad
 Y_5=e_{z_2},\quad Y_6=e_{y_1}+e_{y_2}+e_{z_2}.
\]
Take normal directions
\[
 (1,-1),(2,-1),(1,1),(1,2),(1,3),(1,4)
\]
and normal heights
\((\theta_1,\ldots,\theta_6)=(1,1,1,2,1,3)\), respectively.
The actual six projective points are \(P_i=(\theta_i\sigma_i;Y_i)\),
where \(\sigma_i\) denotes the corresponding displayed direction.
Eliminating four support-coordinate columns in their coordinate
matrix leaves determinant \(-17\); the six points are independent.
The preceding calculation implies
\(\mathcal W'_c=(I_{f,c})^{\oplus2}\). The first three points in
\eqref{eq:quad-extra} evaluate the displayed basis of \(I_{f,c}\)
as the identity matrix.

For an untouched pair \(i=2a-1,i'=2a\), \(a\geq2\), put
\(\beta_i=(1,c_i)\).
The projected products
\[
 sH_i-y_iK_1-c_iy_iK_2,\qquad
 tH_i-y_iK_2-c_iy_iK_3
\]
give elements
\begin{equation}\label{eq:quad-four-columns}
 \beta_{i'}(y_i-y_{i'})L_{i,s}(z),\quad
 \beta_{i'}(y_i-y_{i'})L_{i,t}(z),
\end{equation}
and the analogous two elements with \(i,i'\) interchanged.
Here the projection can be calculated by first subtracting the
base-quadratic terms in \(\mathcal U\), and then subtracting
linear combinations of \(\kappa_i z_j,\kappa_{i'}z_j\).
If a remaining coefficient in the \(j\)-th layer is
\(a\beta_i+\gamma\beta_{i'}\), this last subtraction replaces
\(y_i z_j(a\beta_i+\gamma\beta_{i'})\) by
\(\gamma\beta_{i'}(y_i-y_{i'})z_j\), which proves the asserted form.

We check that the two forms for each fixed index are independent on
\(\langle z_1,z_2\rangle\). Let the normal directions of layer \(j\)
be \(\sigma_\nu=(a_\nu,b_\nu)\), \(\nu=1,2\), and let its independently
variable normal heights be \(\theta_1,\theta_2\). Write
\(M=(\sigma_1;\sigma_2)\) and \(d_\nu=M^{-1}e_\nu\).
Solving the support equations for the three lifts and differentiating
with respect to \(\theta_\nu\), the two coefficients of
\((L_{i,s},L_{i,t})\) in layer \(j\) have Jacobian columns
\[
 \lambda_i(d_\nu)(a_\nu+c_ib_\nu)
                   \binom{a_\nu}{b_\nu},\qquad
 \lambda_i(v)=\frac{\det(\beta_i,v)}
                    {\det(\beta_i,\beta_{i'})}.
\]
Both scalar factors are nonzero if
\(\sigma_\nu\cdot\beta_i\ne0\) for both \(\nu\).
The Jacobian is then invertible. Thus general heights in the first
two layers make both forms independent; the finitely many such
conditions hold simultaneously. They are compatible with the core
rank condition, since all are nonempty opens in the same irreducible
parameter space.

For each pair, \eqref{eq:quad-four-columns} and its two companions
span a four-dimensional space \(\mathcal V_a\). These spaces are
independent, have zero core restriction, and have total dimension
\(2h-4\). Together with the six-dimensional core quotient they reach
the upper bound \(2h+2\). At the last two points assigned to pair \(a\)
in \eqref{eq:quad-extra}, its four columns give an invertible block:
the two directions \(\beta_i,\beta_{i'}\) are independent, as are the
two layer forms in each direction. The other pair spaces vanish there
and all pair spaces vanish at the core points. The evaluation matrix
is block triangular with invertible diagonal blocks.
For scalar independence use the three displayed core quadrics, followed
by \((y_i-y_{i'})z_1,(y_i-y_{i'})z_2\); their evaluation matrix is the
identity.
\end{proof}

Take \(q\) additional trace points, first among
\eqref{eq:quad-extra} and then general if necessary.
As long as these impose independent scalar conditions on \(I_f\),
their vector evaluation on \(\mathcal W'\) has maximal rank.
Normal-degree elimination in \eqref{eq:quad-elimination} identifies
the kernel and cokernel of \(\mu_M\) with those of this evaluation.
For clarity, \(K\otimes S_1\to KS_1\) is injective:
a relation first gives an element of \(\Omega\); its projection in
\(\mathcal W'\) vanishes, so that element is zero because
\(\Omega\to\mathcal W'\) is an isomorphism; then
\eqref{eq:quad-flag} kills the remaining mixed coefficients.
The pure normal parts of degrees two and three are covered by the
three lifts and their normal multiples. The remaining cokernel is
precisely the evaluation cokernel. Consequently
\begin{equation}\label{eq:quad-middle-ranks}
 \dim\ker\mu_M=\max\{2h+2-2q,0\},\qquad
 \dim\operatorname{coker}\mu_M=\max\{2q-2h-2,0\}.
\end{equation}

For \(n=3\nu+2\geq8\), choose
\[
 h=2\nu-2,\quad l=\nu+2,\quad q=h+1,\quad
 \dim K=2\nu+1,\quad \dim V=E(3\nu,2).
\]
The trace count is \(p_f+q=\nu(3\nu+1)\), and
\(\dim K+\dim V=E(n,2)\). Thus \(\mu_M\) is bijective.
For \(n=3\nu+1\geq7\), choose
\[
 h=2\nu-2,\quad l=\nu+1,\quad q=\nu-1,\quad
 \dim V=E(3\nu-1,2).
\]
Now \(p_f+q=\nu(3\nu-1)\), and
\(\dim K+\dim V=\lceil E(n,2)\rceil\).
Equation~\eqref{eq:quad-middle-ranks} gives surjectivity.
In both cases the trace endpoint is integral, so the cone splitting
and the open-set argument prove the required full endpoint from the
quadratic theorem in \(n-2\) variables.

\subsection{The injective endpoint in the remaining residue class}

Keep the latter parameters, but choose the \(q=h/2\) extra trace points
\[
 E_0=e_{y_1}+e_{z_1},\qquad
 E_a=e_{y_{2a-1}}+e_{z_1}\quad(2\leq a\leq h/2).
\]
An element of \(\Omega\) has a unique expression
\[
 k_s=\sum\alpha_iH_i+aK_2+bK_3,\qquad
 k_t=\sum\beta_iH_i-aK_1-bK_2.
\]
Write \(w_\omega=\pi\phi(\omega)\). The old middle kernel is
\(\{\omega:w_\omega(E_a)=0\text{ for every }a\}\).
Add the point \(e_s\) to \(Z_1\).
Since \(K_1(e_s)=1\) and the other basis quadrics vanish there,
the new residual space omits \(K_1\). The new middle kernel is therefore
the subspace of the old kernel on which the coefficient of \(K_1\)
in the relation is zero. Writing
\(H_i=su_i+tv_i\), this coefficient is
\begin{equation}\label{eq:quad-contraction}
 C(\omega)=-\sum_i\alpha_i u_i-a(t+U_2)-bU_3.
\end{equation}
The corrections in \(\mathcal U\) and \(V\otimes\langle s,t\rangle\)
do not alter it.

Here is an explicit core calculation for the parameters used in the
preceding proof:
\[
\begin{aligned}
u_1&=y_1+3z_1+15z_2,&v_1&=y_1-3z_1-5z_2,\\
u_2&=y_2+5z_1+27z_2,&v_2&=2y_2-5z_1-9z_2,\\
U_2&=-4z_1-12z_2,&V_2&=-y_1-2y_2+3z_1+3z_2,\\
U_3&=10z_1+132z_2,&V_3&=y_1+y_2-11z_1-47z_2.
\end{aligned}
\]
The coefficients of \(y_1,y_2,t,z_1\) in \(C=0\) force
\(\alpha_1=\alpha_2=a=b=0\).
The remaining two core directions, \((0,H_1),(0,H_2)\), have projected
values \((30,60),(75,75)\) at \(E_0\), with determinant \(-2250\).
One can check these values without solving the full core system.
Set \(x=y_1,y=y_2,z=z_1,z_2=0\).
The coefficient pair for \((0,H_i)\) is
\(-u_i(U_2,V_2)-v_i(U_3,V_3)\).
Subtracting
\(\kappa_1(-y-41z)+\kappa_2(x+33z)\) for \(i=1\), and
\(\kappa_1(y-70z)+\kappa_2(-x+56z)\) for \(i=2\), leaves respectively
\(30(1,2)(x-y)z\) and \(75(1,1)(x-y)z\).

Thus the joint core map
\(\omega\mapsto(C(\omega),w_\omega(E_0))\) is injective.
For each untouched pair, the two projected directions
\((0,H_i),(0,H_{i'})\) have the forms
\[
 \beta_{i'}(y_i-y_{i'})L_{i,t},\qquad
 \beta_i(y_{i'}-y_i)L_{i',t}.
\]
The Jacobian calculation above allows both \(z_1\)-coefficients to
be nonzero simultaneously with the core condition.
If \(C(\omega)=0\), its \(y_i\)-coefficient first gives
\(\alpha_i=0\) for every \(i\geq3\).
Restriction to the core, together with \(w_\omega(E_0)=0\), then
kills all core parameters. Finally the evaluation at \(E_a\) kills
\(\beta_i,\beta_{i'}\) for its pair, since the displayed two vectors
are independent. Hence the new middle map is injective.

The new residual dimension is \(2\nu\), and
\[
 2\nu+E(3\nu-1,2)=\frac{3\nu(\nu+1)}2=\lfloor E(n,2)\rfloor.
\]
Scalar independence persists because \(K_1\) separates the added point
from all previous points. Pure trace forms vanish at \(e_s\), so the
cone splitting remains valid. Keeping \(e_s\) fixed, the same marked
cone family still dominates the trace configuration space; intersecting
the middle-rank open with the trace-isomorphism open proves the full
injective endpoint.

\subsection{The quadratic step in three normal directions}
\label{subsec:quadratic-three-normal}

We prove the remaining quadratic induction step.  Throughout this
subsection, $h\geq 8$ and $h\equiv2\pmod3$, and we put
\[
\begin{gathered}
 m=h+4,\qquad n=h+7,\qquad
 T=k[y_1,\ldots,y_h,z_1,\ldots,z_4],\\
 S=T[s_1,s_2,s_3],\qquad P=(s_1,s_2,s_3).
\end{gathered}
\]
The construction below gives a set $Z_1$ of $2h+12$ points outside the
trace $\mathbf P^{m-1}$ and a set $Z_2$ of $m(m+1)/3$ trace points, with
all projections of $Z_1$ contained in $Z_2$, such that
\begin{equation}\label{eq:c3-middle}
 \bigl(K\otimes S_1\bigr)\oplus
 \bigl(V\otimes\langle s_1,s_2,s_3\rangle\bigr)
 \longrightarrow P_3\cap I_{Z_1}(3)
\end{equation}
is an isomorphism.  Here $K=P_2\cap I_{Z_1}(2)$ and $V=I_{Z_2,T}(2)$.
Their dimensions will be $h+6=n-1$ and $m(m+1)/6$, respectively.
Consequently, quadratic ideal generation in $m=n-3$ variables implies
quadratic ideal generation in $n$ variables: the two dimensions add to
$n(n+1)/6$, and the trace multiplication is an isomorphism at its
integral critical count.

\subsubsection*{The cone family and its coefficient map}
Choose distinct nonzero parameters $t_i$, and a primitive cube root
$\omega$.  Set
\begin{align*}
 v_i&=(1,t_i,t_i^2),& \ell_i(s)&=s\mathbin{\cdot}v_i,\\
 \sigma_i^+&=(\omega^2t_i^2,\omega t_i,1),&
 \sigma_i^-&=(\omega t_i^2,\omega^2t_i,1),\\
 \theta_i^+&=-\omega^2,&\theta_i^-&=\omega.
\end{align*}
Over the trace coordinate point $e_i$ place the two cone points
$(\theta_i^+\sigma_i^+;e_i)$ and
$(\theta_i^-\sigma_i^-;e_i)$.  The vectors $\sigma_i^\pm$ are
independent and annihilate $v_i$.  Moreover,
\begin{equation}\label{eq:c3-gram}
 \theta_i^+\sigma_i^+-\theta_i^-\sigma_i^-=(t_i^2,-2t_i,1),
 \qquad
 (\sigma_i^+\mathbin{\cdot}v_j)
 (\sigma_i^-\mathbin{\cdot}v_j)
 =(t_i-t_j)^2(t_i^2+t_it_j+t_j^2).
\end{equation}
We choose the $t_i$ so that the last expression is nonzero whenever
$i\ne j$.

Partition the first six indices into two triples, leave $\{7,8\}$ as
a pair, and partition any remaining indices into triples.  Write
$\pi_B=\sum_{i\in B}e_i$ for a part $B$.  In each layer $z_j$, put
trace points at $e_{z_j}$ and at
$\pi_B+\zeta_{j,B}e_{z_j}$ for all parts $B$, where the $\zeta_{j,B}$
are nonzero.  Lift the first three of these points, namely $e_{z_j}$
and the points belonging to the first two triples, to cone points
whose three normal-coordinate vectors are independent.  There are
three cone points and $(h+4)/3$ trace points in each layer.
In addition to the $h$ trace coordinate points, choose
\[
 f_h=\frac{h^2+2h-8}{3}
\]
free trace points in the base $z=0$, and four further trace points.
The latter four will remain in the fixed subspace on
$y_1,\ldots,y_8,z_1,\ldots,z_4$.  The total trace count is
\[
 h+f_h+4\frac{h+4}{3}+4=\frac{(h+4)(h+5)}3.
\]

The mixed equations at the cone points are independent.  Thus
$K\to k[s_1,s_2,s_3]_2$, given by restriction to $y=z=0$, is onto,
and its kernel has basis
\[
 H_i=\ell_i(s)y_i+\text{terms involving the }z_j.
\]
Only $H_1,\ldots,H_6$ have layer corrections.  For each normal
quadratic $Q$, choose a lift $K_Q\in K$, linearly in $Q$.  At each
base point its mixed coefficient $A_i(Q)\in k^3$ satisfies
\begin{equation}\label{eq:c3-lift}
 \sigma_i^\pm\mathbin{\cdot}A_i(Q)
   =-\theta_i^\pm Q(\sigma_i^\pm).
\end{equation}
The three equations in a layer then determine its coefficient
uniquely.  These choices can be made compatibly whenever further base
indices are added.

Put $U=\langle s_1,s_2,s_3\rangle$ and
\[
 \Omega_h=\ker\bigl(U\otimes K\longrightarrow k[s_1,s_2,s_3]_3\bigr).
\]
Since restriction $K\to k[s]_2$ is onto, $\dim\Omega_h=3h+8$.
For $\eta=(k_1,k_2,k_3)\in\Omega_h$, write
\[
 \sum_{a=1}^3s_ak_a=\sum_b x_bR_b(s),
 \qquad x_b\in\{y_1,\ldots,y_h,z_1,\ldots,z_4\},
\]
and subtract $\sum_bx_bK_{R_b}$.  The result has normal degree one,
so it is $s\mathbin{\cdot}P_h(\eta)$ for a vector-valued quadric
$P_h(\eta)$ on the trace.  Let $\Phi_h$ denote the vector-valued
quadrics arising from $K_{00}\otimes T_1$, where
$K_{00}=\langle H_1,\ldots,H_h\rangle$.

At a trace point supporting a cone point with normal vector $a$, the
value of such a vector quadric satisfies $a\mathbin{\cdot}F=0$.
At $e_i$ there are two such conditions.  Denote the direct sum of
these allowed value spaces, with unrestricted $k^3$ at all other
trace points, by $A(Z_2)$.  Consider the square map
\begin{equation}\label{eq:c3-Dh}
 D_h:\Omega_h\oplus(K_{00}\otimes T_1)\longrightarrow A(Z_2),
 \qquad (\eta,\phi)\longmapsto
       \operatorname{ev}_{Z_2}\bigl(P_h(\eta)+\phi\bigr).
\end{equation}
Indeed, both dimensions equal
\[
 3h+8+h(h+4)=3|Z_2|-(2h+12).
\]
The kernels of $D_h$ and \eqref{eq:c3-middle} are naturally isomorphic.
In particular, one map is invertible exactly when the other is.  To see this,
start with a relation in \eqref{eq:c3-middle}.  Its normal-degree-three
part gives an element of $\Omega_h$; its normal-degree-two part
uniquely determines the coefficients of the $K_QT_1$ terms.  The
remaining relation has normal degree one and says that
$P_h(\eta)+\phi$ belongs to $V\otimes U$, or equivalently has zero
values on $Z_2$.  Conversely, a pair in the kernel of $D_h$ uniquely supplies the remaining
$V\otimes U$ coefficients and hence an original relation.  The dimensions of
\eqref{eq:c3-middle} agree.  This argument is ordinary coefficient
elimination and uses no ideal-generation assertion for the chosen
special trace.

\subsubsection*{Enlargement by three base variables}
We next show that invertibility of $D_h$ implies invertibility of
$D_{h+3}$ for a suitable enlargement.  Keep every old point fixed, add
three new base indices $B$, their coordinate trace points and their
two cone points each, and choose their $t_b$ generally.  All old lifts
restrict to their original values, while
$H_b=\ell_b(s)y_b$ for $b\in B$.  The kernel of restriction on the
source of \eqref{eq:c3-Dh} is the direct sum of
\begin{enumerate}
\item the nine vectors $U\otimes\langle H_b:b\in B\rangle$;
\item the $6h+9$ products consisting of old $H_i$ times new $y_b$,
and new $H_b$ times arbitrary old or new base variables;
\item the twelve products $H_bz_j$.
\end{enumerate}
Every vector in this kernel has zero value at all old trace points.
The first two groups, restricted to the base, form a vector-quadric
space of dimension $6h+18$, as we now verify.

On the base, the products $H_iy_j$ have coefficient $v_i$ on $y_iy_j$.
They are independent: diagonal coefficients involve $v_i$, and an
edge $ij$ involves the independent vectors $v_i,v_j$.  Write
$\lambda_{ij}=v_i\times v_j$,
$\sigma_i^+\times\sigma_i^-=c_iv_i$, and
$L_i=(t_i^2,-2t_i,1)$.  Modulo the product space, measure an edge
coefficient $b_{ij}$ by $-\lambda_{ij}\mathbin{\cdot}b_{ij}$.
Put $q_{ij}=(t_i-t_j)^2(t_i^2+t_it_j+t_j^2)$.
The vector identity
\[
 \lambda_{ij}=
 \frac{\sigma_j^+(\sigma_j^-\mathbin{\cdot}v_i)
       -\sigma_j^-(\sigma_j^+\mathbin{\cdot}v_i)}{c_j}
\]
and \eqref{eq:c3-lift} give
\[
 \lambda_{ij}\mathbin{\cdot}
 A_j\bigl((s\mathbin{\cdot}u_i)\ell_i\bigr)
 =-\frac{q_{ij}}{c_j}\,L_j\mathbin{\cdot}u_i.
\]
Consequently the edge coordinate of the sum of the products
\[
 (s\mathbin{\cdot}u_i)H_i-y_iK_{(s\mathbin{\cdot}u_i)\ell_i}
\]
is
\[
 -\frac{q_{ij}}{c_j}L_j\mathbin{\cdot}u_i
 +\frac{q_{ij}}{c_i}L_i\mathbin{\cdot}u_j.
\]
Multiplication of this row by $c_ic_j/q_{ij}$ and the invertible
change of variables $w_i=c_i u_i$ therefore give
\begin{equation}\label{eq:c3-motion}
 L_i\mathbin{\cdot}w_j-L_j\mathbin{\cdot}w_i.
\end{equation}
Choose three old indices as roots.  With all old $w_i=0$, the nine
root--new edge coefficients determine the three new vectors $w_b$,
since the three root vectors $L_i$ are independent.  Hence the nine
new motions are independent modulo the product space.

It remains to interpolate this space by actual points.  After removing
its three new diagonal columns, its coefficient description has two
columns spanning $\langle v_i,v_j\rangle$ on every edge between an old
nonroot and a new vertex and on the three new--new edges; on each of
the nine root--new edges it has three columns spanning $k^3$.  The
latter columns may also have coefficients on the former edges.  The
number of two-column edges is $3h-6$, so the off-diagonal dimension is
\[
 2(3h-6)+27=6h+15=3(2h+5).
\]

Here is an explicit interpolation argument.  Assign positive integer
exponents $a_i$ close to $1,\ldots,h-3$ on old nonroots, exponents
close to $M,M+1,M+2$ on new vertices, and much larger exponents on the
three roots.  Choose $M$ large, then perturb and clear denominators
so that all relevant edge sums are distinct.  The old-nonroot--new
edges occur in matching groups of sizes
$1,2,3,\ldots,3,2,1$; no three consecutive edges form a star.  Their
number is divisible by three, and the final three new--new edges
form a triangle.  By a general choice of the three new conic points,
the normals of every such triple of chords are independent.  This
choice is possible even with the old conic points fixed: two chords
with a common endpoint meet there, and a third chord not containing
that endpoint does not pass through it; for three disjoint chords,
varying a new endpoint prevents persistent concurrence.

Evaluate at $2h+5$ points
\[
 y(\tau_j)=(\tau_j^{a_1},\ldots,\tau_j^{a_{h+3}}),
 \qquad \tau_j=T^{b_j},\qquad 0<b_1<\cdots<b_{2h+5}.
\]
In the determinant, the maximal power of $T$ groups each three
successive two-column edges into two successive point blocks.
The corresponding six-by-six leading coefficient is, up to a
nonzero factor, the determinant of the three chord normals.
For completeness, if the three coefficient planes have bases
$(A_1,A_2)$, $(B_1,B_2)$, $(C_1,C_2)$, this coefficient is
\[
 \det(A_1,A_2,B_1)\det(B_2,C_1,C_2)
 -\det(A_1,A_2,B_2)\det(B_1,C_1,C_2),
\]
which equals the determinant of their plane normals up to sign.
Each root--new edge subsequently contributes an invertible
three-by-three block.  All extra coefficients of those columns have
strictly smaller edge degrees and therefore cannot cancel this
leading term.  Adding the three new coordinate points handles the
three diagonal columns.  We have obtained an invertible
$(6h+18)$-square evaluation block at $2h+8$ new base points.

Finally add, in each layer, the point
$\pi_B+\zeta_je_{z_j}$.  On the twelve columns $H_bz_j$, the four new
point blocks are
\[
 \zeta_j[\,v_b:b\in B\,],\qquad 1\le j\le4,
\]
which are invertible.  These twelve columns vanish on all new base
points.  Ordering old rows first, then new base rows, then new layer
rows, the enlarged map is therefore
\[
 \begin{pmatrix}D_h&0&0\\ *&A&0\\ *&*&B\end{pmatrix},
 \qquad \det A\ne0,\quad\det B\ne0.
\]
This proves the enlargement.  Notice that
$f_{h+3}-f_h=2h+5$, exactly the number of new free base points used.
Scalar quadratic independence can be retained simultaneously:
quadrics involving the three new base variables have dimension
$3h+6\ge2h+8$ and impose independent conditions at the new coordinate
and general base points.  The four new layer rows are distinguished
by the monomials $y_bz_j$ for a fixed new index $b$.  Their nonempty
scalar-rank opens intersect the nonempty determinant opens just
constructed.

\subsubsection*{An explicit initial configuration}
\label{subsec:c3-initial}
We give the finite initial calculation in full reproducible form.
Take $h=8$, $t_i=i$, and work first over $\mathbf Q(\omega)$.
The eight coordinate trace points and sixteen base cone points are
as above.  The twenty-four free base trace points, in the coordinates
$(y_1,\ldots,y_8)$, are the rows of Table~\ref{tab:c3-base}; their four
$z$ coordinates are zero.  The four layer records are in
Table~\ref{tab:c3-layers}: the trace points of layer $j$ are
\[
 e_{z_j},\quad
 (e_1+e_2+e_3)+\zeta_{j,1}e_{z_j},\quad
 (e_4+e_5+e_6)+\zeta_{j,2}e_{z_j},\quad
 (e_7+e_8)+\zeta_{j,3}e_{z_j},
\]
and the first three are lifted using the three listed normal vectors.
The four final trace points are the rows of
Table~\ref{tab:c3-final}.  All entries in these tables are rational
integers, not algebraic parameters.

\begin{table}[htbp]\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrrr}
138&583&868&822&783&65&262&121\\
508&780&461&484&668&389&808&215\\
97&500&30&915&856&400&444&623\\
781&786&3&713&457&273&739&822\\
235&606&968&105&924&326&32&23\\
27&666&555&10&962&903&391&703\\
222&993&433&744&30&541&228&783\\
449&962&508&567&239&354&237&694\\
225&780&471&976&297&949&23&427\\
858&939&570&945&658&103&191&645\\
742&881&304&124&761&341&918&739\\
997&729&513&959&991&433&520&850\\
933&687&195&311&291&602&997&904\\
512&867&964&518&403&604&874&36\\
492&249&762&817&414&425&681&178\\
376&562&904&720&795&691&756&384\\
89&450&680&521&111&798&168&534\\
861&403&380&502&751&31&481&45\\
316&721&869&1007&630&608&593&404\\
663&175&173&515&233&1006&13&790\\
205&553&943&881&562&238&415&527\\
353&976&868&592&362&471&932&276\\
676&562&624&981&747&6&393&803\\
878&841&978&908&961&759&525&829
\end{tabular}
\caption{Free base points for the three-normal initial configuration.}
\label{tab:c3-base}
\end{table}

\begin{table}[htbp]\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{c|c|ccc}
$j$&$(\zeta_{j,1},\zeta_{j,2},\zeta_{j,3})$&
$a_{j,0}$&$a_{j,1}$&$a_{j,2}$\\\hline
1&$(133,532,797)$&$(575,211,437)$&$(973,58,493)$&$(891,374,584)$\\
2&$(568,205,964)$&$(517,424,497)$&$(833,366,425)$&$(355,2,552)$\\
3&$(554,639,806)$&$(628,340,470)$&$(615,29,824)$&$(236,651,182)$\\
4&$(564,599,186)$&$(882,94,818)$&$(565,817,872)$&$(837,954,262)$
\end{tabular}
\caption{Layer parameters and normal-coordinate vectors.}
\label{tab:c3-layers}
\end{table}

\begin{table}[htbp]\centering\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{rrrrrrrrrrrr}
34&862&967&690&73&86&889&18&464&15&773&774\\
288&256&276&113&817&640&190&353&298&72&172&164\\
262&541&975&173&673&280&664&729&302&466&720&330\\
509&486&117&25&320&396&352&432&816&193&265&112
\end{tabular}
\caption{The final four trace points, with the $y$ coordinates first.}
\label{tab:c3-final}
\end{table}

Here are precise instructions and intermediate values for the
calculation, so that it requires no further data.  Reduce modulo
$1009$ and set $\omega=374$; then
$374^2+374+1\equiv0\pmod{1009}$.  Order variables as
$(s_1,s_2,s_3,y_1,\ldots,y_8,z_1,\ldots,z_4)$ and monomials
$x_{i_1}\cdots x_{i_d}$ lexicographically by their nondecreasing
index tuples.  Form the evaluation matrices $E_K$ on the 42 quadratic
monomials in $P_2$ at the 28 cone points, and $E_V$ on the 78 trace
quadratic monomials at the 52 trace points.  Order points as in their
construction: base coordinates or base cone pairs first, followed by
free base points where applicable, successive layers, and final
points.  Row reduction, scanning columns from left to right and using
the first available nonzero pivot, gives
\[
 \operatorname{rank}E_K=28,\qquad
 \operatorname{rank}E_V=52.
\]
The determinants on their pivot columns are respectively $948$ and
$604$ modulo $1009$.  The four layer-normal determinants are
$832,164,963,296$.

For each evaluation matrix, use its reduced row-echelon form to make
a kernel basis: in increasing order of free columns, set that free
coordinate to one and all other free coordinates to zero.  Multiply
each of the 14 resulting $K$ basis vectors by each of the 15 variables,
then multiply each of the 26 resulting $V$ basis vectors by
$s_1,s_2,s_3$.  The resulting cubic coefficient matrix has 680 rows
and 288 columns.  Forward elimination with the same first-pivot rule
has 288 pivots.  If the original row labels are carried along during
elimination, the square submatrix on those pivot rows, in pivot order,
has determinant
\[
 280\pmod{1009}.
\]
These assertions involve only the displayed integer tables, the
sixteen explicit algebraic cone points, and addition, multiplication
and inversion in $\mathbf F_{1009}$.

Every column of this cubic matrix lies in $P_3\cap I_{Z_1}(3)$.
Evaluation of $P_3$ on $Z_1$ has rank 28, since multiplication by
$s_1$, which is nonzero at all cone points, carries the full-rank
quadratic evaluation to cubic evaluation.  Therefore
\[
 \dim(P_3\cap I_{Z_1}(3))=(680-364)-28=288,
\]
and the initial middle map is an isomorphism.  The two nonzero
evaluation minors ensure that the kernel bases are defined over a
localization of $\mathbf Z[\omega]$ at the prime
$(1009,\omega-374)$.  Thus the nonzero reduced cubic determinant
proves that its characteristic-zero determinant is nonzero as well.
This uses the displayed algebraic formulas for the first sixteen
cone points; the other coordinates are the literal integers in the
tables.  The initial $D_8$ is consequently invertible.

The enlargement now proves invertibility for every $h=8+3a$.
Finally, the marked cone family used here is irreducible and dominates
the space of ordered trace configurations: normal coordinates vary
independently over each designated trace label.  Middle-map
invertibility and scalar independence are nonempty open conditions
by the construction.  If quadratic ideal generation holds in
$m=n-3$ variables, trace bijectivity is another nonempty open in this
same family.  Intersecting these opens and applying the exact cone
splitting proves the quadratic step for every $n\equiv0\pmod3$,
$n\ge15$.

\begin{proof}[Proof of Theorem~\ref{thm:quadratic-column}]
The theorem of Fr\"oberg and L\"ofwall \cite[Theorem~6.2]{FL02}
supplies the cases \(n\leq12\).
Assume \(n>12\), and induct on \(n\).
If \(n\equiv2\pmod3\), the two-normal construction gives the integral
endpoint from the theorem in \(n-2\) variables.
If \(n\equiv1\pmod3\), that construction and its one-point enlargement
give the surjective and injective endpoints, respectively, again from
\(n-2\) variables.
If \(n\equiv0\pmod3\), then \(n\geq15\), and the three-normal
construction gives the integral endpoint from \(n-3\) variables.
Every predecessor is smaller than \(n\). The reduction to critical
point counts therefore proves the assertion for every
\(n\leq p<N_2(n)\).
\end{proof}

\section{The cubic case}\label{sec:cubic}

We prove the degree-three case by adding two variables at a time.
The construction used below retains all three normal degrees of a
cubic.  This is essential: the relations in the two upper normal
degrees contribute to the final interpolation problem.

\begin{theorem}\label{thm:cubic}
For every \(n\geq2\), general points in \(\mathbf P^{n-1}\) satisfy
the ideal generation conjecture in initial degree three.
\end{theorem}

\subsection{Reduction to a cone construction}
The cases \(n\leq11\) follow from
Gesmundo--Kayser--Telen~\cite[Theorem~5.1]{GKT25}.
Their table uses projective dimension: the two largest cases needed
here are \(165\) points in \(\mathbf P^9\) and \(214,215\) points in
\(\mathbf P^{10}\), within the respective bounds \(207\) and \(267\).
The elementary case of \(\mathbf P^1\) can also be treated directly.

Observe that
\[
 E(m,3)=\frac{m(m+1)(m+2)}{24}
\]
is integral exactly when \(m\not\equiv1,3,5\pmod8\).
Indeed, divisibility by \(3\) is automatic.  If \(m\) is even, the
two even factors have product divisible by \(8\); if \(m\) is odd,
divisibility by \(8\) is equivalent to \(8\mid m+1\).
Consequently Proposition~\ref{prop:integral-transfer} applies from \(n-1\)
to \(n\) unless \(n\equiv2,4,6\pmod8\).  Its residual hypothesis is
quadratic injectivity at
\[
 \left\lceil\frac{n(n+1)}8\right\rceil.
\]
This is supplied by Theorem~\ref{thm:quadratic-column}, since for \(n\geq10\)
\[
 \left\lceil\frac{n(n+1)}8\right\rceil
 \leq\left\lfloor\frac{n(n+1)}6\right\rfloor.
\]
It remains to provide a two-variable transfer for every even
\(n\geq12\).

Write \(n=m+2\), put \(T=k[y_0,\ldots,y_{m-1}]\), and set
\[
 S=T[s,t],\qquad U=\langle s,t\rangle,\qquad P=(s,t).
\]
Choose \(p_2=3N_3(m)/4\) points \(Z_2\) in
\(\Lambda=\{s=t=0\}\).  A point attached to \(y\in Z_2\) has a
representative
\[
 z=(\sigma,\mu y),\qquad \sigma\in k^2\setminus\{0\},\quad
 \mu\neq0.
\]
Let \(Z_1\) consist of \(p_1=3(m+2)^2/4\) such points, and set
\[
 K=P_3\cap I_{Z_1}(3),\quad V=I_{Z_2,T}(3),\quad
 M=P_4\cap I_{Z_1}(4).
\]
Every member of \(V\), viewed as a polynomial in \(S\), vanishes on
the attached points.  Separating the pure \(y\)-part of a polynomial
therefore gives
\[
 I_{Z_1\cup Z_2}(3)=V\oplus K.
\]
Multiplication splits into the trace multiplication and the map
\begin{equation}\label{eq:cubic-middle}
 K\otimes S_1\ \oplus\ V\otimes U\longrightarrow M .
\end{equation}
When the scalar evaluations have full rank,
\[
 \dim K=\frac{(m+2)^2}{4},\qquad \dim V=\frac{N_3(m)}4.
\]
Thus \eqref{eq:cubic-middle} is square.  Its size, in terms of
\(n=m+2\), is \((4n^3-3n^2+2n)/12\).

The attachment pattern specifies an irreducible parameter space:
the ordered points of \(Z_2\) are free, and their normal directions
and heights are free.  This space dominates the ordered trace
configuration space.  Hence one full-rank instance of
\eqref{eq:cubic-middle} gives a nonempty open set that meets the
pullback of the inductive trace open set.  We may therefore use
specially supported trace points to construct the middle map,
without requiring that special trace to satisfy ideal generation.

\subsection{Eliminating the upper normal degrees}
Write a residual cubic as
\[
 F=C+\sum_c B_cy_c+A,\qquad
 C\in\operatorname{Sym}^3U,\quad
 B_c\in\operatorname{Sym}^2U,\quad A\in U\otimes T_2.
\]
Suppose the projection of \(K\) onto its \(C,B\) coefficients is
onto.  Let \(K_{00}\subset U\otimes T_2\) be its kernel, and choose
linear lifts
\[
 K_R=R+a(R),\qquad K_{Q,c}=Qy_c+a(Q,c)
\]
for \(R\in\operatorname{Sym}^3U\) and
\(Q\in\operatorname{Sym}^2U\).
Define
\[
 \Omega=\{(k_s,k_t)\in K^2:sC(k_s)+tC(k_t)=0\},
 \qquad
 \mathcal X=\Omega\oplus
  \bigl(\operatorname{Sym}^2U\otimes\textstyle\bigwedge^2T_1\bigr)
  \oplus(K_{00}\otimes T_1).
\]

\begin{lemma}\label{lem:cubic-elimination}
There is a linear map \(\Phi:\mathcal X\longrightarrow U\otimes T_3\)
with the following properties.  Its image is
\((K S_1)\cap(U\otimes T_3)\).  At every attached point
\((\sigma,\mu y)\), it satisfies \(\sigma\cdot\Phi(y)=0\).
If
\[
 \mathcal A(Z_2)=
 \{(v_y)\in(k^2)^{Z_2}:
           \sigma\cdot v_y=0\text{ for every point attached to }y\},
\]
then the kernel of \eqref{eq:cubic-middle} is naturally the kernel of
\begin{equation}\label{eq:cubic-D}
 D:\mathcal X\longrightarrow\mathcal A(Z_2),
 \qquad D=\operatorname{ev}_{Z_2}\Phi.
\end{equation}
With at most two independent normal directions above each support,
\(\dim\mathcal A(Z_2)=2p_2-p_1\).
\end{lemma}

\begin{proof}
Consider a tensor
\[
 k_s\otimes s+k_t\otimes t+\sum_b k_b\otimes y_b
       +V_s\otimes s+V_t\otimes t
\]
in the source of \eqref{eq:cubic-middle}.
Its normal-degree-four equation says
\((k_s,k_t)\in\Omega\).  The normal-degree-three equation uniquely
sets
\[
 C(k_b)=-sB_b(k_s)-tB_b(k_t)=:R_b.
\]
Write \(B(k_b)=\sum_cQ_{bc}y_c\).  The normal-degree-two equation
determines the symmetric part of the array \(Q_{bc}\) through
\[
 \sum_{b,c}Q_{bc}y_by_c=-sA(k_s)-tA(k_t).
\]
Its antisymmetric part is arbitrary and is precisely an element of
\(\operatorname{Sym}^2U\otimes\bigwedge^2T_1\).
Thus
\[
 k_b=K_{R_b}+\sum_cK_{Q_{bc},c}+\kappa_b,
       \qquad \kappa_b\in K_{00}.
\]
These equations define \(\Phi=\sum_bA(k_b)y_b\).
The remaining equation is
\(\Phi+sV_s+tV_t=0\).  It has a solution with \(V_s,V_t\in V\)
exactly when \(\Phi\) vanishes on \(Z_2\); then that solution is
unique.  Every preceding elimination was reversible.
Moreover, \(\Phi\in KS_1\) vanishes at each attached point; since it
has normal degree one, this is equivalent to
\(\sigma\cdot\Phi(y)=0\).
Finally each support contributes two scalar coordinates minus the
number of its independent normal directions.
\end{proof}

\subsection{The supported configurations and their lifts}
Let \(H\) be a graph on the \(m\) trace coordinates.  Include in
\(Z_2\) the vertices \(e_i\), the points
\(\pi_{ij}=e_i+\lambda_{ij}e_j\) for \(i<j\), and
\[
 \frac{m(m+1)(m-2)}8
\]
additional free points.  Attach two points above every vertex;
above \(\pi_{ij}\), attach one point if \(ij\in H\) and two otherwise.
Directions at a double support are independent.  The required
number of attached points is equivalent to
\begin{equation}\label{eq:cubic-edge-count}
 |H|=\frac{m^2-8m-12}{4}.
\end{equation}
If the direction at a single support is \(\sigma_{ij}\), write
\(\ell_{ij}=\sigma_{ij,t}s-\sigma_{ij,s}t\).

\begin{lemma}\label{lem:cubic-supported}
For these configurations,
\[
 K_{00}=\bigoplus_{ij\in H}k\,\ell_{ij}y_iy_j,
 \qquad \dim K=4+3m+|H|=\frac{(m+2)^2}{4},
\]
and the projection onto the \(C,B\) coefficients is onto.
The lifts can be chosen with \(a(Q,c)=y_cL_c(Q)\), where
\(L_c(Q)\) is a vector-valued linear form.
\end{lemma}

\begin{proof}
For a member of \(U\otimes T_2\), the two vertex equations kill the
coefficient of each \(y_i^2\).  A double-edge support then kills the
coefficient of \(y_iy_j\), whereas a single-edge support restricts it
to \(k\ell_{ij}\).  This proves the formula for \(K_{00}\).
For arbitrary \(C,B\), first solve the two equations for each
coefficient of \(y_i^2\); then solve the one or two equations for
each coefficient of \(y_iy_j\).  The same independent normal
directions make each solve possible.

Here are the explicit equations used below.  Write
\(L_c(Q)=\sum_j\alpha_{cj}(Q)y_j\).
For a cone point \((\sigma,\mu e_c)\), and for a point above the
edge joining \(c\) and \(j\), respectively, they are
\begin{equation}\label{eq:cubic-local-lifts}
\begin{aligned}
 \sigma\cdot\alpha_{cc}(Q)&=-Q(\sigma)/\mu,\\
 \sigma\cdot\alpha_{cj}(Q)&=
 \begin{cases}
 -\bigl(Q(\sigma)/\mu+\sigma\cdot\alpha_{cc}(Q)\bigr)/\lambda_{cj},
       &c<j,\\
 -Q(\sigma)/\mu-\lambda_{jc}\sigma\cdot\alpha_{cc}(Q),
       &j<c .
 \end{cases}
\end{aligned}
\end{equation}
At a single support choose any fixed linear solution of its one
equation.  Likewise the coefficients \(\beta_{ij}(R)\) of \(a(R)\)
are obtained from
\[
 \sigma\cdot\beta_{ii}(R)=-R(\sigma)/\mu^2,\qquad
 \sigma\cdot
  \bigl(\beta_{ii}+\lambda_{ij}\beta_{ij}
                   +\lambda_{ij}^2\beta_{jj}\bigr)
     =-R(\sigma)/\mu^2.
\]
These formulas follow by evaluating the cubic at its cone point.
In particular \(L_c(Q)\) uses only the data at \(c\) and its
incident edges, not the vertex data at their other endpoints.
\end{proof}

We use the following graph for every even \(m\geq10\).
Start with
\[
 A_0=\{0,1,2,3,4\},\qquad B_0=\{5,6,7,8,9\},\qquad
 H_0=\{17,28\}.
\]
Successively add \(b_j=8+2j\) to \(B\) and \(a_j=9+2j\) to \(A\),
with
\begin{equation}\label{eq:cubic-periodic-graph}
 N_H(b_j)=A_{\mathrm{old}}\setminus\{0\},\qquad
 N_H(a_j)=B_{\mathrm{old}}\setminus\{5,6\}.
\end{equation}
There is no edge \(a_jb_j\) in \(H\).  The graph remains bipartite,
and each step adds \(m-3\) edges, which preserves
\eqref{eq:cubic-edge-count}.  Thus triangles never occur.
For general directions, multiplication
\(K_{00}\otimes T_1\to U\otimes T_3\) is injective: a cubic monomial
is supported by at most two graph edges, whose normal linear forms
are independent when both occur.

\subsection{Adding a pair of variables}
At a step from \(m\) to \(m+2\), denote the new variables by
\(w_1=b_{j+1}\) and \(w_2=a_{j+1}\), and retain every old point.
Put \(N_1=A_{\mathrm{old}}\setminus\{0\}\) and
\(N_2=B_{\mathrm{old}}\setminus\{5,6\}\).
Restriction \(w_1=w_2=0\) maps the new space \(\mathcal X\) onto
the old one.  This follows either from the elimination equations,
using compatible local lifts, or directly by lifting its
\(\Omega\), antisymmetric, and \(K_{00}\) coordinates separately.
Let \(\mathcal X_{\mathrm{new}}\) be its kernel.
All products from this kernel vanish on the old trace space, so in
compatible bases
\begin{equation}\label{eq:cubic-triangular}
 D_{m+2}=
 \begin{pmatrix}D_m&0\\ *&D_{\mathrm{new}}\end{pmatrix},
 \qquad
 \dim\mathcal X_{\mathrm{new}}
       =\frac{3m^2}{2}+3m-3.
\end{equation}
The latter count follows by taking differences in
\[
 \dim\mathcal X=(2\dim K-5)+3\binom m2+m|H|.
\]

We describe explicit coordinates on \(\mathcal X_{\mathrm{new}}\).
There are \(2m-3\) coordinates whose products have no term linear
in \(w_1,w_2\): they are
\[
 \ell_{iw_b}y_iw_b\otimes w_{b'},\quad
       i\in N_b,\ b,b'\in\{1,2\},
 \qquad Q\otimes(w_1\wedge w_2),\quad
       Q\in\operatorname{Sym}^2U .
\]
The remaining coordinates number \(3m^2/2+m\).  Their linear
parts are pure in \(w_1\) or \(w_2\).
For \(w=w_b\), after invertible column changes they are the following
vector-valued quadrics on the old trace space:
\begin{equation}\label{eq:cubic-linear-families}
\begin{array}{ll}
 \ell_{ij}y_iy_j,&ij\in H,\\
 \ell_{iw}y_iy_c,&i\in N_b,\quad 0\leq c<m,\\
 y_i\bigl(L_w(Q)-L_i(Q)\bigr)|_{w=0},
       &0\leq i<m,\quad Q\in\{s^2,st,t^2\},\\
 y_iL_w(u\ell_{iw})|_{w=0},
       &i\in N_b,\quad u\in\{s,t\},\\
 \displaystyle a(uQ)|_{w=0}+
       \sum_jy_jL_w\bigl(u\alpha_{wj}(Q)\bigr)|_{w=0},
       &u\in\{s,t\},\quad Q\in\{s^2,st,t^2\}.
\end{array}
\end{equation}
Here \(w=0\) means both new coordinates are set to zero.
To check the list, substitute the local lifts into
Lemma~\ref{lem:cubic-elimination}.  The first two families come
from \(K_{00}\otimes T_1\), and the third from
\(Q\otimes(y_i\wedge w)\).
For the fourth, the product associated to
\((\ell_{iw}y_iw,0)\in\Omega\) has linear part
\(-y_i(L_i(u\ell_{iw})+L_w(u\ell_{iw}))/2\).
Adding half of the corresponding third-family column gives the
fourth family, up to sign.  The same substitution for
\((K_{Q,w},0)\) gives the last family after adding half of the
appropriate third-family columns.
This also accounts for every coordinate: their total, together
with the \(2m-3\) higher coordinates, equals
\(\dim\mathcal X_{\mathrm{new}}\).

Choose
\[
 \frac{3m^2}{4}+\frac m2
\]
of the new free trace points in the form
\(p+\varepsilon(c_1w_1+c_2w_2)\), with \(p\) in the old space.
Keep another \(m/2\) new free points away from the old space.
There are also \(m-3\) new single-edge supports, each contributing
one allowed evaluation coordinate.
Let \(B_{11}\) evaluate \eqref{eq:cubic-linear-families} at the
first group, with weights \(c_1,c_2\), and let \(B_{22}\) evaluate
the higher coordinates at the single-edge supports and the second
group.  Dividing the first \(3m^2/2+m\) evaluation rows by
\(\varepsilon\) gives at \(\varepsilon=0\)
\[
 \begin{pmatrix}B_{11}&0\\ *&B_{22}\end{pmatrix}.
\]
Thus
\begin{equation}\label{eq:cubic-leading}
 \det D_{\mathrm{new}}(\varepsilon)
  =\varepsilon^{3m^2/2+m}\det B_{11}\det B_{22}
       +O\bigl(\varepsilon^{3m^2/2+m+1}\bigr).
\end{equation}
It remains to make these two fixed-type blocks nonsingular.

\subsection{The two evaluation blocks}
First consider \(B_{22}\).
At the support of \(iw_b\), the same-index column
\(\ell_{iw_b}y_iw_b\otimes w_b\) has a nonzero scalar evaluation,
whereas all the other higher columns vanish there.
After these \(m-3\) pivots, pair the remaining \(m-3\) cross
columns, leaving one, with index \(i_0=1\), unpaired.
For each pair use a point supported on its two old vertices and
\(w_1,w_2\).  Its two rows give the two independent normal lines.
Two final points supported on \(\{i_0,w_1,w_2\}\) see the leftover
cross column and the three columns
\[
 w_1w_2\bigl(L_{w_2}(Q)-L_{w_1}(Q)\bigr),
       \qquad Q=s^2,st,t^2.
\]
The resulting last block is \(4\times4\).
Proposition~\ref{prop:cubic-certificates} provides parameters for
which it is nonsingular.  Its coefficients depend only on the
two new vertices and their incident edges, so this is the same
nonzero polynomial at every step.

For \(B_{11}\), call the first two families in
\eqref{eq:cubic-linear-families} the local columns.
A face is a vertex or an edge of the old coordinate simplex.
On a face \(F\), the number of local columns in direction \(b\) is
\[
 t_b(F)=\mathbf1_{\{F\in H\}}+|F\cap N_b|\leq2.
\]
Call \(F\) full or half according as this number is two or one.
The inequality follows from bipartiteness: three local columns
on an edge would give a triangle after adding \(w_b\).
Call the third and fourth families the star columns, and the last
family the six remaining columns.

Take the following rows on the ten-coordinate initial pool:
\begin{equation}\label{eq:cubic-root-rows}
\begin{aligned}
 &\text{one point on every pool face with }t_b(F)>0,
       \text{ in pure direction }w_b;\\
 O_1={}&\{\{5\},\{6\},\{7\},\{8\},\{9\},\{0\},
                          \{7,8\},\{7,9\},\{8,9\}\},\\
 O_2={}&\{\{0\},\{1\},\{2\},\{3\},\{4\},\{5\},\{6\},
                          \{1,2\},\{1,3\},\{2,3\}\}.
\end{aligned}
\end{equation}
Use one additional point on each listed optional face in its
specified pure direction.  The two initial-pool blocks have sizes
\(86\) and \(74\), respectively.

For an old pair \((a_j,b_j)\), assign a face involving two old
pairs to the earlier pair.  Use one pure-direction point on every
full face assigned to \(j\), and thirteen points with general
direction weights on
\[
 S_j=\{a_j,b_j,0,5,6\}.
\]
In direction \(w_1\), the half faces involving the pair are
\[
 \{a_j\},\ \{a_j,b_j\},\ \{a_j,0\},\ \{a_j,5\},\ \{a_j,6\};
\]
in direction \(w_2\), they are
\[
 \{b_j\},\ \{a_j,b_j\},\ \{b_j,0\},\ \{b_j,5\},\ \{b_j,6\}.
\]
There are no full faces of the pair inside \(S_j\).
There are sixteen star columns for the pair: five from \(a_j\)
and three from \(b_j\) in the first direction, and three and five
in the second.  Consequently the thirteen points give a square
\(26\times26\) block consisting of these sixteen star columns
and the ten half-face columns.

These rows and columns factor the determinant of \(B_{11}\).
Indeed, every pair column has a factor \(y_{a_j}\) or \(y_{b_j}\).
Pool rows annihilate all pair columns, and the rows assigned to
a later pair annihilate earlier pair columns.  Within a pair
block, each full-face row sees precisely its two local columns;
the thirteen points on \(S_j\) annihilate these full-face columns.
Therefore, up to nonzero coordinate factors and a sign,
\begin{equation}\label{eq:cubic-factorization}
 \det B_{11}
  =\det R\prod_j
      \left(\det E_j\prod_{\substack{F\text{ full}\\
                                  F\text{ assigned to }j}}
                         \det(\ell_F,\ell'_F)\right).
\end{equation}
Here \(R\) is the \(160\times160\) initial-pool block and every
\(E_j\) is the same \(26\times26\) polynomial construction, with
its coordinate names changed.  Their nonsingularity for some
parameters is established in
Proposition~\ref{prop:cubic-certificates}.

\subsection{Compatible parameters and conclusion}
We must ensure that the successive nonvanishing conditions can be
imposed on one configuration.  The locality in
\eqref{eq:cubic-local-lifts} gives this directly.
The determinant of \(R\) uses only the old pool data and the new
vertices and their edges to the pool.
The determinant of \(E_j\) uses the vertex data at \(a_j,b_j\),
their edges to \(0,5,6\), and the new data on these five coordinates.
In particular it does not use the vertex-cone data at \(0,5,6\).
The \(4\times4\) determinant for \(B_{22}\) likewise uses only
new vertex and incident-edge data.

A nonzero polynomial \(f(x,y)\) remains a nonzero polynomial in
\(y\) for \(x\) in a nonempty open set: exclude the common zero
set of its coefficients.  At the initial level \(m=10\), impose
both the nonvanishing of the middle map and this coefficient-open
condition for \(R\); both are nonempty by
Proposition~\ref{prop:cubic-certificates}.
For every subsequent pair, retain the coefficient-open condition
for its future \(26\times26\) block.
When adding the next pair, each existing block is a nonzero
polynomial in the shared new parameters and its own evaluation
points.  Their finite product is nonzero.
The future condition for the new pair remains a nonempty open
condition with the pool fixed, because its old-side parameters
exclude the vertex data at the three fixed roots.
Intersect these conditions with the nonzero normal determinants
and the nonzero \(4\times4\) determinant.
The parameter space is irreducible, so the intersection is
nonempty.

Equations \eqref{eq:cubic-leading} and
\eqref{eq:cubic-triangular} now give an invertible map \(D\) at
every even level \(m\geq10\).
This also proves scalar independence of the trace if it has not
already been imposed.  Indeed, Lemma~\ref{lem:cubic-elimination}
gives injectivity of \eqref{eq:cubic-middle}; if
\(\dim V>N_3(m)/4\), its source would be larger than its target,
contrary to that injectivity.  Scalar independence of the cone
points in degree three follows from
Lemma~\ref{lem:cubic-supported}, and independence in degree four
follows by multiplication by a linear form nonzero at the points.
Thus the middle map is an isomorphism with the asserted dimensions.

Finally restore a general trace in the irreducible attachment
family and apply induction in \(n\).
The two-variable construction handles every even exceptional
level \(n\geq12\); the integral hyperplane transfer handles every
other level.  Together with the published cases \(n\leq11\) and
the quadratic residual theorem, this proves the two cubic critical
counts for all \(n\).  Point-count monotonicity proves
Theorem~\ref{thm:cubic}.

\section{Finite determinants for the cubic construction}
\label{sec:cubic-determinants}

The four determinants used in the cubic construction can be specified
without listing their entries.  We give the point coordinates by an
integer recurrence, construct the matrices by polynomial evaluation,
and record the elimination results.  All the arithmetic in the first
three constructions takes place in $\mathbb F_{1009}$.

\begin{proposition}\label{prop:cubic-certificates}
The cubic construction has the following nonvanishing properties.
\begin{enumerate}
\item For $m=10$, the middle multiplication map is an isomorphism.
\item The $160$ root rows in the passage from $m=10$ to $m=12$
      are independent on the new source.
\item The $26$-dimensional pair block is invertible.
\item The final four-dimensional block is invertible.
\end{enumerate}
Each assertion holds on a nonempty open subset of the corresponding
space of cone and trace parameters over every characteristic-zero field.
\end{proposition}

\subsection{Conventions for the computations}

For $h\in\mathbb Z/2^{64}\mathbb Z$, replace $h$ by
\[
 h\longleftarrow
 6364136223846793005h+1442695040888963407\pmod {2^{64}}.
\]
After this replacement define a draw from $[a,b)$ by
\begin{equation}\label{eq:cubic-draw}
 a+\bigl(\lfloor h/2^{32}\rfloor\bmod(b-a)\bigr).
\end{equation}
Every draw advances the state once, including a draw whose value is
subsequently discarded.  Residues in $\mathbb F_{1009}$ are represented
by $0,\ldots,1008$.

The degree-$e$ monomials in $z_1,\ldots,z_v$ are ordered
lexicographically by decreasing exponent: first those with exponent
$e$ on $z_1$, then those with exponent $e-1$, and so on, applying the
same rule recursively to the remaining variables.  A subcollection
inherits this order.  Polynomial coefficients are column vectors.
For a matrix $A$, its canonical kernel matrix $K(A)$ is obtained as
follows.  Scan columns from left to right; in each column use the first
available nonzero row as pivot, normalize it, and eliminate below it.
The free columns, in increasing order, determine the kernel basis:
set the corresponding free coordinate to one, the other free coordinates
to zero, and solve backwards for the pivot coordinates.  Thus
$AK(A)=0$.

The determinant recorded below is that of the submatrix on the selected
pivot columns and the original pivot rows, the latter listed in their
selection order.  It is the product of the unnormalized pivots.  These
conventions specify both the intermediate kernel bases and each reported
minor uniquely.

\subsection{The initial middle map and the root rows}

Begin with state $h=20261108$.  Use trace indices $0,\ldots,9$ and
single-edge set $\{\{1,7\},\{2,8\}\}$.  A cone datum is a pair
$(\sigma,\mu)$, with $\sigma=(1,t)$ and $\mu\ne0$.
For a request for $c\in\{1,2\}$ cone data, first draw $c$ distinct
slopes from $[0,1009)$, rejecting repeated draws, and then draw their
$c$ heights from $[1,1009)$ in the same order.

For each vertex, in increasing order, request two cone data.  Then visit
all pairs $i<j$ in lexicographic order.  For each pair draw
$\lambda_{ij}$ from $[1,1009)$, then request one cone datum on a single
edge and two otherwise.  The trace supports are $e_i$ and
$e_i+\lambda_{ij}e_j$.  A datum $(\sigma,\mu)$ over support $y$ means
the actual point $(\sigma,\mu y)$ in coordinates
$(s,t,y_0,\ldots,y_9)$.
Finally draw $110$ free trace points.  Each has first coordinate one
and its other nine coordinates are successive draws from $[0,1009)$.
List the trace points as vertices, edge supports, and free points,
in these respective orders.

Let $E_P$ evaluate the monomials of $(s,t)_3$ at the $108$ cone points,
and let $E_T$ evaluate the degree-three trace monomials at the $165$
trace points.  Put
\[
 K=K(E_P),\qquad V=K(E_T).
\]
Form $M$ by multiplying the columns of $K$ successively by
$s,t,y_0,\ldots,y_9$, and then the columns of $V$ by $s,t$.
For each multiplier retain the order of the kernel basis.  The rows
are the ordered monomials of $(s,t)_4$.  This is the actual middle
multiplication matrix.

Continue the same sequence of draws.  Add trace indices $10,11$ and
single edges
\[
 \{i,10\}\ (1\le i\le4),\qquad
 \{i,11\}\ (7\le i\le9).
\]
Keep all old data.  First generate the two new vertices' cone data,
then visit all pairs $i<j$ in lexicographic order and generate data
only for pairs with a new endpoint, using the preceding rule.
Let $E'_P$ be the new cone evaluation matrix and $K'=K(E'_P)$.
Let $R$ be the rows of $K'$ belonging to monomials not involving
$y_{10},y_{11}$, and set $K^0=K'K(R)$.

Form a matrix $C$ whose columns are the products of $K^0$ by the twelve
old variables, followed by the products of $K'$ by $y_{10},y_{11}$.
It has $254$ columns.  Let $C_{\ge2}$ comprise its rows of total
$(s,t)$-degree at least two, and put
\[
 \Phi=C K(C_{\ge2}).
\]
Its $177$ columns have $(s,t)$-degree one and restrict to zero when
$y_{10}=y_{11}=0$.  For $b=1,2$, extract their coefficients of
$y_{9+b}$; these are $\langle s,t\rangle$-valued quadrics in the ten
old trace variables.

For the first direction put $N_1=\{1,2,3,4\}$, and for the second put
$N_2=\{7,8,9\}$.  The ordered face lists are:
\begin{enumerate}
\item the vertices in $N_b$, in increasing order;
\item the pairs $i<j$, in lexicographic order, for which
$\mathbf1_{\{i,j\}\in H}+|\{i,j\}\cap N_b|\ge1$;
\item for $b=1$, the faces
$\{5\},\{6\},\{7\},\{8\},\{9\},\{0\},
\{7,8\},\{7,9\},\{8,9\}$; for $b=2$, the faces
$\{0\},\{1\},\{2\},\{3\},\{4\},\{5\},\{6\},
\{1,2\},\{1,3\},\{2,3\}$.
\end{enumerate}
For each face draw $\eta$ from $[1,1009)$, using support $e_i$ for a
vertex and $e_i+\eta e_j$ for a pair $i<j$.  The draw is made even
for a vertex.  Complete the first direction before the second.
Evaluate the corresponding vector-valued quadrics, listing the
$s$-component before the $t$-component at each point.  Stacking these
rows gives the root matrix.

The resulting elimination is as follows:
\begin{center}
\begin{tabular}{lrrr}
\hline
Matrix & Size & Rank & Selected determinant\\
\hline
$E_P$ & $108\times144$ & $108$ & $1008$\\
$E_T$ & $165\times220$ & $165$ & $274$\\
$M$ & $650\times542$ & $542$ & $995$\\
$E'_P$ & $147\times196$ & $147$ & $903$\\
$R$ & $144\times49$ & $36$ & $697$\\
$C_{\ge2}$ & $287\times254$ & $77$ & $859$\\
First root direction & $86\times177$ & $86$ & $217$\\
Second root direction & $74\times177$ & $74$ & $588$\\
Root matrix & $160\times177$ & $160$ & $103$\\
\hline
\end{tabular}
\end{center}
All entries in the last column are in $\mathbb F_{1009}$.
The first two ranks give $\dim K=36$ and $\dim V=55$.
Every column of $M$ vanishes at the cone points, and its target has
dimension $650-108=542$.  The nonzero determinant therefore proves
assertion~(1).

For assertion~(2), restriction of $K'$ lands in the old
$36$-dimensional kernel.  Moreover, the high-normal image of $C$ has
at most eight coefficients of normal degree three and $69$ of normal
degree two: these are precisely the coefficients involving a new trace
variable.  Its rank is consequently at most $77$ before specialization.
The table proves equality.  The $17$ higher-order columns described in
the cubic construction lie in the kernel of the root rows.  The root
rank $160$ is therefore the required rank on their quotient.

\subsection{The pair block}

Restart the recurrence at $h=851$ and use ordered indices
\[
 0<5<6<10<11<12<13,
 \qquad b=10,\ a=11,\ w_1=12,\ w_2=13.
\]
Every draw in this paragraph is from $[1,1009)$.  At each vertex draw
two distinct slopes, rejecting repeats, then their two heights.
Visit all edges lexicographically.  On an edge, first draw its slope
or distinct slopes, then its $\lambda$, then its heights.  The only
single edges are $\{11,12\}$ and $\{10,13\}$.

Construct the linear lifts $L_c(Q)$ from the vertex and edge equations
\eqref{eq:cubic-local-lifts}.  At a single edge solve its one equation
by setting the $t$-component of the coefficient vector to zero.
Let $Q$ run in the order $s^2,st,t^2$.  In direction $w_1$, list the
three motion columns for $i=a$, then the two extra columns for $a$,
then the three motion columns for $i=b$, then the five half-face
columns for $a$.  In direction $w_2$, list the three motion columns for
$i=a$, then the three motion columns for $i=b$, then the two extra
columns for $b$, then the five half-face columns for $b$.
Explicitly, these columns are
\[
 \begin{array}{ll}
 \text{motion:}& y_i(L_{w_j}(Q)-L_i(Q)),\\
 \text{extra:}& y_iL_{w_j}(s\ell),\quad y_iL_{w_j}(t\ell),\\
 \text{half-face:}& \ell y_i y_c,
 \end{array}
\]
where $i=a$ in direction one and $i=b$ in direction two for the last
two types, $\ell=t_{iw_j}s-t$, and $c$ runs over
$i$, the other member of $\{a,b\}$, $0,5,6$, in that order.
All columns are restricted to coordinates $0,5,6,10,11$.

For each of thirteen samples, draw five point coordinates in this
order and then two direction coordinates $(v_1,v_2)$.  Multiply a
column from direction $j$ by $v_j$, evaluate it, and list its two
components as consecutive rows.  The resulting $26\times26$ matrix
has determinant
\[
 527\pmod {1009}.
\]
This proves assertion~(3).  In particular the computation uses the
same cone coefficients in every column; the entries are not chosen
independently.

\subsection{The four-dimensional block}

Here it is simpler to give rational coordinates.  Write $x,u,v$ for
the leftover old coordinate and the two new coordinates.  All edge
parameters $\lambda$ equal one.  Use the following cone data:
\begin{center}
\begin{tabular}{ll}
\hline
Trace support & $(\sigma,\mu)$\\
\hline
$e_u$ & $((1,0),1),\ ((0,1),2)$\\
$e_v$ & $((1,0),3),\ ((0,1),4)$\\
$e_x+e_u$ & $((1,2),2)$\\
$e_x+e_v$ & $((1,1),3),\ ((2,1),5)$\\
$e_u+e_v$ & $((1,1),2),\ ((1,-1),3)$\\
\hline
\end{tabular}
\end{center}
At the single edge $xu$, set the $s$-component of the lift coefficient
to zero.  The four columns are
\[
 (2,-1)xuv,\qquad uv(L_v(Q)-L_u(Q)),\quad Q=s^2,st,t^2.
\]
Their evaluation at $(x,u,v)=(1,1,1),(1,2,3)$, in component order
$s,t$, is
\[
 \begin{pmatrix}
 2&-2/15&-1/15&2/15\\
 -1&-7/60&7/30&17/60\\
 12&-63/10&1/10&33/10\\
 -6&-1/5&39/10&-23/10
 \end{pmatrix},
 \qquad \det=-\frac{603}{40}.
\]
\subsection{Passage to characteristic zero}

Lift the primitive parameters in the first three constructions to
their integer representatives, and form the cone points
$(\sigma,\mu y)$ over $\mathbb Q$. The selected pivot minors are
units at $1009$, so the same kernel charts are defined over
$\mathbb Z_{(1009)}$ and reduce to the displayed matrices.
The structural rank bounds and the nonzero pivot minors preserve
all intermediate dimensions. Thus each final nonzero minor lifts
to a nonzero rational minor. Clearing denominators gives a nonzero
polynomial in the parameters; the rational fourth determinant
does so directly. These polynomials remain nonzero over any
characteristic-zero field, proving
Proposition~\ref{prop:cubic-certificates}.

\end{document}